\documentclass[11pt, a4paper]{article}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage[numbers]{natbib}
\usepackage{lmodern}
\usepackage{mathpazo}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\numberwithin{equation}{section}
\usepackage[hmargin=1in,vmargin=0.97in]{geometry}
\usepackage{indentfirst}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue,
    pdftitle={Gauge Rigidity of Pointed Coquasi--Hopf Liftings of Diagonal Type},
    pdfauthor={Yazi Wang},
    pdfsubject={Gauge rigidity of pointed coquasi--Hopf liftings of diagonal type},
    pdfkeywords={coquasi-Hopf algebra, Nichols algebra, lifting, gauge equivalence, Gerstenhaber-Schack cohomology, reflection}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{rmk}[thm]{Remark}
\newtheorem{mainthm}{Theorem}

\newcommand{\GG}{{}^{G}_{G}\mathcal{YD}^{\omega}}
\newcommand{\YD}{\mathcal{YD}}
\newcommand{\bB}{\mathcal B}
\newcommand{\BV}{\mathcal B(V)}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\corad}{\operatorname{corad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\C}{\mathcal C}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \vspace{1.1em}
    {\large\@author\par}
  \end{center}%
}
\makeatother

\title{Lifting of pointed coquasi-Hopf algebras of diagonal type}
\author{Yazi}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a finite abelian group with a normalized $3$-cocycle
$\omega$, and let $B$ be a finite-dimensional Nichols algebra of
diagonal type in the corresponding twisted Yetter--Drinfeld category.
We prove that every pointed coquasi--Hopf lifting of
$B\#_\omega\mathbb CG$ is gauge equivalent to this bosonization.
For each prescribed graded isomorphism we construct a gauge trivial
on the tensor square of the coradical and a filtered
coquasi--bialgebra isomorphism inducing the prescribed one.
The proof uses the full Gerstenhaber--Schack complex of $B$, whose
scalar row accounts for the variation of the reassociator.
We show that the third cohomology of this complex vanishes in every
root lattice degree.  Reflections reduce the proof to a rank-one bar
calculation and minimal relations involving at most two generators.
\end{abstract}



\section{Introduction}

To what extent does the associated graded algebra determine a
pointed coquasi--Hopf algebra?  In the Hopf case, Angiono and
Garc\'{\i}a Iglesias proved that every finite-dimensional pointed
Hopf algebra over $\mathbb C$ with abelian group of group-like
elements is a cocycle deformation of its associated graded Hopf
algebra \cite[Corollary~1.2]{AG19}.  In the coquasi--Hopf setting,
Huang, Liu, Yang and Ye described the finite-dimensional connected
coradically graded pointed coquasi--Hopf algebras of diagonal type
as bosonizations \cite[Theorem~5.7]{QQG}.

For a pointed coquasi--Hopf algebra $L$, passage to the associated
graded algebra retains only the restriction of the reassociator to
the coradical $L_0$.  In lifting a graded bosonization, one must
therefore allow the reassociator to vary along with the product
and coproduct.  Our first theorem shows that a single gauge, trivial
on $L_0\otimes L_0$, suffices to recover the bosonization up to
filtered isomorphism.

Let $G$ be a finite abelian group, let $\omega\in Z^3(G,\mathbb C^\times)$
be normalized, and put $S=\mathbb CG$.  In the braided category
$\C=\GG$ of finite-dimensional left-left twisted Yetter--Drinfeld
modules, let $V=\bigoplus_{i=1}^{\theta}V_i$ be a sum of one-dimensional
objects.  Suppose that the Nichols algebra $B=\BV$ is finite-dimensional.
Set $H=B\#_\omega S$.  A lifting $L$ of $H$ is a finite-dimensional
pointed coquasi--Hopf algebra with a fixed graded coquasi--Hopf
isomorphism $\rho:\gr_{\corad} L\to H$.  We use $\rho$ to identify
$L_0$ with $S$.

\begin{mainthm}\label{thm:main}
For every lifting $L$ of $H$, there are a normalized convolution-invertible
gauge $F$ on $L$ and a filtered coquasi--bialgebra isomorphism
$\psi:L^F\to H$ such that
\[
 F|_{L_0\otimes L_0}=\varepsilon\otimes\varepsilon,
 \qquad \gr_{\corad}\psi=\rho.
\]
The quasi-antipode transported along $\psi$ differs from that of
$H$ by a convolution-invertible functional.  Thus $L$ and $H$ are
gauge equivalent as coquasi--Hopf algebras.
In particular, the categories of finite-dimensional comodules
$\operatorname{Comod}(L)$ and $\operatorname{Comod}(H)$ are
equivalent as tensor categories.
\end{mainthm}

The effect on the reassociator has a simple description.
If $\pi:H\to S$ is the graded projection, then
$\pi_F=\pi\circ\psi$ is a coalgebra retraction of $L$ onto $S$ and
\begin{equation}\label{eq:pullback}
 \Phi_{L^F}=\omega\circ\pi_F^{\otimes3}.
\end{equation}

For graded deformations of braided bialgebras, Angiono, Kochetov
and Mastnak obtained a rigidity criterion by comparing defining
relations with primitive elements \cite[Theorem~5.3]{AKM}.  The
cochains governing these deformations have at least one input and
one output.  For a lifting, identify the underlying filtered vector
space with $H$ and consider the first order at which any of the three
structure maps differs from its graded counterpart.  After normalization over $S$ and passage to right
coinvariants, the corrections at this degree give maps
\[
 B_+\otimes B_+\longrightarrow B_+,\qquad
 B_+\longrightarrow B_+\otimes B_+,\qquad
 B_+^{\otimes3}\longrightarrow\mathbf1,
\]
where $B_+=\ker\varepsilon_B$.  The last map records the change in the
reassociator and belongs to the scalar row of the full
Gerstenhaber--Schack complex.  Taken together, with a minus sign
on the second map, these corrections form a cocycle of total
degree three.

Give $V_i$ degree $\alpha_i$ in the root lattice
$Q=\bigoplus_i\mathbb Z\alpha_i$.  We denote by $X(B)_\eta$ the
normalized Gerstenhaber--Schack complex in $\C$ consisting of
cochains that raise the $Q$-degree by $\eta$.  A cochain with
$p$ inputs and $q$ outputs has total degree $p+q$, including when
$p=0$ or $q=0$.

\begin{mainthm}\label{thm:vanishing}
For every finite-dimensional Nichols algebra $B=\BV$ of diagonal
type in $\C$ as above,
\[
 H^3(X(B)_\eta)=0\qquad\text{for every }\eta\in Q.
\]
In particular, $\Ext^3_{{}_B^B\YD(\C)}(\mathbf1,\mathbf1)=0$.
\end{mainthm}

A correction that lowers the Nichols degree by $r>0$ has components
of height $-r$, where the height of $\sum_i n_i\alpha_i$ is
$\sum_i n_i$.  Thus Theorem~\ref{thm:main} requires only the
negative heights in Theorem~\ref{thm:vanishing}.  The reason for
considering all heights is that a reflection may change the sign
of the height.  At positive height the column with no inputs can
contribute, just as the scalar row can at negative height.

After the preliminaries in Section~\ref{sec:preliminaries}, we
identify homogeneous cohomology with extensions of the tensor unit.
Using the reflection theorem of Li and Liu
\cite[Theorem~4.14]{LL}, we show in Section~\ref{sec:reflection}
that a reflection at $i$ carries a class of degree $\eta$ to one
of degree $s_i\eta$ for the reflected Nichols algebra.  Finiteness
of the support yields a sequence of reflections reversing the sign
of the height.

In Section~\ref{sec:third} we rule out nonzero classes of height
zero in total degree three.  We can then consider the first
reflection at which the height changes from negative to positive.
Since only one coordinate changes, we are left with a rank-one
bar calculation or a minimal relation of degree $n\alpha_i+\alpha_j$.
In the latter case the relation would span a copy of a third
summand $V_t$, forcing a diagram excluded in Angiono's proof of
Proposition~4.1 \cite{Angiono13}.

In Sections~\ref{sec:deformation-complexes} and~\ref{sec:lifting}
we return to liftings.  We normalize the corrections over $S$ and
show that every coboundary of the required degree on $B$ comes
from a change of coordinates and a gauge on the bosonization.
Theorem~\ref{thm:vanishing} then allows us to remove the corrections
one degree at a time, proving Theorem~\ref{thm:main}.

\section{Preliminaries}\label{sec:preliminaries}

We work over $\Bbbk=\mathbb C$ and take tensor products over $\Bbbk$
unless a subscript indicates otherwise.  We suppress summation signs
in Sweedler notation and associate tensor powers to the left.
We use two gradings on $B$.  The $G$-grading determines the
associativity constraint, whereas the root lattice grading records
the degrees of generators under reflections.

\subsection{Coquasi--Hopf algebras and gauges}

A \emph{coquasi--bialgebra} is a coalgebra $(K,\Delta,\varepsilon)$
equipped with coalgebra maps
$m:K\otimes K\to K$ and $u:\Bbbk\to K$, giving a unital
multiplication, and a convolution-invertible functional
$\Phi:K^{\otimes3}\to\Bbbk$.  Write $ab=m(a\otimes b)$ and $1=u(1)$.
For $a,b,c,d\in K$, the multiplication satisfies
\begin{equation}\label{eq:coquasi-associativity}
 a_1(b_1c_1)\Phi(a_2,b_2,c_2)
 =\Phi(a_1,b_1,c_1)(a_2b_2)c_2.
\end{equation}
The reassociator $\Phi$ satisfies the pentagon identity
\begin{equation}\label{eq:coquasi-pentagon}
 \Phi(a_1,b_1,c_1d_1)\Phi(a_2b_2,c_2,d_2)
 =\Phi(b_1,c_1,d_1)\Phi(a_1,b_2c_2,d_2)\Phi(a_2,b_3,c_3).
\end{equation}
It is normalized by
\[
 \Phi(1,a,b)=\Phi(a,1,b)=\Phi(a,b,1)
                  =\varepsilon(a)\varepsilon(b).
\]
A coquasi--Hopf algebra is a coquasi--bialgebra equipped with
a quasi-antipode.  We shall need the quasi-antipode only at the end
of the proof of Theorem~\ref{thm:main}.

We write $*$ for convolution with respect to the tensor-product
coalgebra structure on each tensor power of $K$.
A \emph{gauge} is a convolution-invertible functional
$F:K\otimes K\to\Bbbk$ satisfying
$F(1,a)=F(a,1)=\varepsilon(a)$.  The gauge transformation leaves the
coalgebra and unit unchanged and replaces multiplication and the
reassociator by
\begin{align}
 a\cdot_Fb&=F(a_1,b_1)a_2b_2F^{-1}(a_3,b_3),
 \label{eq:gauge-multiplication-prelim}\\
 \Phi^F&=(\varepsilon\otimes F)*(F\circ(\id\otimes m))*\Phi*
 (F^{-1}\circ(m\otimes\id))*(F^{-1}\otimes\varepsilon).
 \label{eq:gauge-associator}
\end{align}

For a pointed coquasi--Hopf algebra $K$, the coradical is $K_0=\Bbbk G(K)$, where $G(K)$
is the group of group-like elements.  Put $K_{-1}=0$ and
$K_n=\Delta^{-1}(K_0\otimes K+K\otimes K_{n-1})$ for $n\geq1$.
We write $\gr_{\corad}K=\bigoplus_{n\geq0}K_n/K_{n-1}$ and give
tensor powers the total filtration.  For a lifting $L$, the product
and coproduct preserve this filtration.  The reassociator of
$\gr_{\corad}L$ is the pullback of $\Phi_L|_{L_0^{\otimes3}}$ along
the degree-zero projection.

\subsection{Twisted Yetter--Drinfeld modules of diagonal type}

We retain $G$, $\omega$ and $\C=\GG$ from the introduction.
An object $U$ of $\C$ is a $G$-graded vector space with a projective
action of $G$ on each $U_g$.  For $u_g\in U_g$ the coaction is
$u_g\mapsto g\otimes u_g$.  With the conventions of
\cite[Sections~2.1 and~3]{YD-module}, the associativity constraint is
\begin{equation}\label{eq:YD-associator-convention}
 a_{U,V,W}\bigl((u_g\otimes v_h)\otimes w_k\bigr)
   =\omega(g,h,k)^{-1}u_g\otimes(v_h\otimes w_k).
\end{equation}
The factor set of the action on $U_g$ is $\widetilde\omega_g$.
In dimension one the action on $L=\Bbbk x$ of degree $g$ has the
form $h\rhd x=\chi(h)x$, where the projective character $\chi$
satisfies
\begin{equation}\label{eq:projective-character}
 \chi(h)\chi(k)=\widetilde\omega_g(h,k)\chi(hk),
 \qquad
 \widetilde\omega_g(h,k)
 =\frac{\omega(h,k,g)\omega(g,h,k)}{\omega(h,g,k)}.
\end{equation}
Conversely, each such pair $(g,\chi)$ defines a one-dimensional
object.  If $M=\Bbbk y$ is supported at $h$ with projective character
$\psi$, then the braiding is
\[
 c_{L,M}(x\otimes y)=\psi(g)y\otimes x.
\]
The tensor product $L\otimes M$ is supported at $gh$ and has projective
character
\begin{equation}\label{eq:tensor-character}
 (\chi\otimes_\omega\psi)(u)
 =\chi(u)\psi(u)
   \frac{\omega(u,g,h)\omega(g,h,u)}{\omega(g,u,h)}.
\end{equation}
These formulas follow from the action and tensor product in
\cite[Section~2.4]{LL}.

In particular, if $V_i=\Bbbk x_i$ corresponds to $(g_i,\chi_i)$, the
braiding of $V=\bigoplus_i V_i$ is of \emph{diagonal type},
\[
 c(x_i\otimes x_j)=q_{ij}x_j\otimes x_i,
 \qquad q_{ij}=\chi_j(g_i).
\]

The category $\C$ is semisimple.  Indeed, on each $U_g$ conjugation
by the projective action defines an ordinary group action on
endomorphisms.  Averaging a projection onto an invariant subspace
therefore gives an invariant projection.

\subsection{Nichols algebras and bosonization}

The Nichols algebra of an object $V$ in a braided tensor category is the
connected graded braided Hopf algebra generated by $V$ whose primitive
subobject is $V$.  Equivalently, $\bB(V)=T(V)/I(V)$, where $I(V)$ is the largest homogeneous braided Hopf ideal contained in
$\bigoplus_{n\geq2}T^n(V)$.  We write
$B=\bB(V)$ and $B_+=\ker\varepsilon_B$.

We form $T(V)$ degree by degree in $\operatorname{Ind}(\C)$.
If $W$ is a direct summand of $V$, the projection $T(V)\to T(W)$
maps $I(V)$ into $I(W)$, since its image is a homogeneous Hopf ideal
in degrees at least two.  Conversely, the ideal of $T(V)$ generated
by $I(W)$ is a homogeneous Hopf ideal in the same range.  Thus the
inclusion and projection induce split maps between $\bB(W)$ and $B$.

The Nichols grading is connected and compatible with the $G$-grading.
Hence $H=B\#_\omega S$ is a coquasi--Hopf algebra
\cite[Lemma~2.7]{QQG}.  Its degree-zero part $S$ is cosemisimple, so
$H$ is pointed with coradical $S$.  The projection and reassociator
are given by
\[
 \pi(b\# g)=\varepsilon_B(b)g,
 \qquad \Phi_H=\omega\circ\pi^{\otimes3}
\]
by \cite[Theorem~5.2 and Proposition~5.5]{YD-module}.
Taking right coinvariants recovers $B$ as a braided bialgebra
\cite[Theorem~5.7]{YD-module}.  Here $(S,\omega)$ has a preantipode
by \cite[Lemma~6.6]{YD-module}.

\subsection{The root lattice and the braiding}

The grading $\deg x_i=\alpha_i$ of $T(V)$ by
$Q=\bigoplus_i\mathbb Z\alpha_i$ descends to $B$.  Indeed, the automorphisms rescaling
the generators $x_i$ independently preserve $I(V)$, so $I(V)$ is a sum of
weight spaces for the resulting torus action.
Tensor powers carry the sum grading.  A map is
\emph{homogeneous of $Q$-degree} $\gamma$ if it sends degree $\beta$ to degree
$\beta+\gamma$.  For $\gamma=\sum_i n_i\alpha_i$, write
$|\gamma|=\sum_i n_i$ for its height, which may be negative.  On $B$
this is the usual Nichols degree.  Put $Q^+=\sum_i\mathbb N_0\alpha_i$.
For a graded object $Y$ let $\supp Y=\{\gamma\mid Y_\gamma\ne0\}$.

Any two tensor products of the $V_i$ with the same multiplicities
are isomorphic via the braiding.  Let
$\mathcal P$ be the pointed braided fusion subcategory generated by
the lines $\Bbbk x_i$, and let $\Lambda$ be the group of isomorphism
classes of its simple objects.  The assignments
$\alpha_i\mapsto[V_i]$ define a homomorphism $a:Q\to\Lambda$.
For $\gamma\in Q$, choose a one-dimensional representative $a_\gamma$
of the class $a(\gamma)$.  Each homogeneous component of degree $\gamma$
in $B$ is a direct sum of copies of $a_\gamma$.
Define $\vartheta(\gamma)$ and $M(\gamma,\nu)$ by
\[
 c_{a_\gamma,a_\gamma}=\vartheta(\gamma)\id_{a_\gamma\otimes a_\gamma},
 \qquad
 c_{a_\nu,a_\gamma}\circ c_{a_\gamma,a_\nu}
   =M(\gamma,\nu)\id_{a_\gamma\otimes a_\nu}.
\]
These scalars are independent of the chosen representatives.
By the hexagon identities $\vartheta$ is a quadratic form and $M$
is its polarization.  In particular,
\[
 \vartheta(\gamma+\nu)=\vartheta(\gamma)\vartheta(\nu)M(\gamma,\nu),
 \qquad M_{ij}:=M(\alpha_i,\alpha_j)=q_{ij}q_{ji}.
\]
If $a_\gamma\simeq\mathbf1$, then $\vartheta(\gamma)=1$ and
$M(\gamma,\nu)=1$ for all $\nu$.

Retaining the full $Q$-grading allows us to compute the defining
relations in a category with trivial associator.
Let $\C^Q$ be the category of finitely supported $Q$-graded objects
of $\C$ with the induced braiding.  Denote by $\mathcal P_Q$ the
full subcategory of objects $Y$ for which each $Y_\gamma$ is a sum
of copies of $a_\gamma$.

\begin{lemma}\label{lem:lattice-strictification}
There is a degree-preserving braided monoidal equivalence from
$\mathcal P_Q$ to the category of finite-dimensional $Q$-graded vector
spaces with trivial associator and braiding given by the
bicharacter $\chi:Q\times Q\to\Bbbk^\times$ determined by
\begin{equation}\label{eq:lattice}
 \chi(\alpha_i,\alpha_i)=q_{ii},\qquad
 \chi(\alpha_i,\alpha_j)=M_{ij},\qquad
 \chi(\alpha_j,\alpha_i)=1\quad(i<j).
\end{equation}
It preserves the graded dimensions of $B$ and of
$I(V)/(T^+I(V)+I(V)T^+)$, where $T^+=\bigoplus_{n>0}T^n(V)$.
\end{lemma}

\begin{proof}
Choose identifications $a_\gamma\otimes a_\nu\simeq a_{\gamma+\nu}$,
using the unit constraints in degree zero.  The associator and the
braiding then give an abelian $3$-cocycle on $Q$ with trace $\vartheta$.
The function $\gamma\mapsto\chi(\gamma,\gamma)$ agrees with
$\vartheta$ on the basis and has the same polarization.  The two
traces therefore agree on $Q$.  By the Eilenberg--Mac Lane theorem
\cite[Theorem~2.8]{Braunling}, a normalized $2$-cochain identifies
the given cocycle with $(1,\chi)$.  This gives the required equivalence.
Degree by degree it transports the tensor algebra, the largest
homogeneous Hopf ideal in degrees at least two, and the two products
of this ideal with $T^+$.  This proves the assertion on dimensions.
\end{proof}

The order $N_i$ of $q_{ii}=\vartheta(\alpha_i)$ is finite.
Indeed, if $a_{\alpha_i}$ has order $d$ in $\Lambda$, then
$1=\vartheta(d\alpha_i)=q_{ii}^{d^2}$.  Under the equivalence of
Lemma~\ref{lem:lattice-strictification} the rank-one Nichols algebra
becomes $\Bbbk[x_i]/(x_i^{N_i})$
if $N_i>1$, and is polynomial if $N_i=1$.
Indeed, the coefficient of $x_i^{n-1}\otimes x_i$
in $\Delta(x_i^n)$ is $1+q_{ii}+\cdots+q_{ii}^{n-1}$.  For
$N_i>1$ the quantum binomial formula makes $x_i^{N_i}$ primitive
in the tensor algebra.  The coefficient above excludes any relation
of smaller degree, since a relation of least degree must be primitive.  For $q_{ii}=1$ it is nonzero for every $n>0$.
Finite dimensionality of $B$ thus gives $N_i>1$ for every $i$.

\begin{rmk}\upshape\label{rmk:semion-prelim}
The bicharacter in \eqref{eq:lattice} need not descend to
$\Lambda$.  Let $G=C_2=\langle g\mid g^2=1\rangle$ and
$\omega(g^a,g^b,g^c)=(-1)^{abc}$.  There is a one-dimensional simple
object $L$ supported at $g$ with projective character $\chi_L(g)=\mathrm i$.
We have $c_{L,L}=\mathrm i\,\id_{L\otimes L}$.  The tensor product
$L^{\otimes2}$ is supported at $1$, and
\eqref{eq:tensor-character} gives its character at $g$ as
\[
                  \chi_L(g)^2\omega(g,g,g)=(-1)(-1)=1.
\]
Hence $L^{\otimes2}\simeq\mathbf1$.
On $Q=\mathbb Z\alpha$, the bicharacter of \eqref{eq:lattice} is
$\chi(m\alpha,n\alpha)=\mathrm i^{mn}$.  Thus $a_{2\alpha}\simeq\mathbf1$
in $\C$, although $\chi(2\alpha,\alpha)=\chi(\alpha,2\alpha)=-1$.
\end{rmk}

\section{Cohomology under reflections}\label{sec:reflection}

A reflection at $i$ carries cohomology of degree $\eta$ to
cohomology of degree $s_i\eta$ for the reflected Nichols algebra
(Proposition~\ref{thm:graded-reflection-transport}).  To see how
the degree changes, we realize $\eta$ as a shift of the tensor
unit in an extension group and follow this shift through partial
dualization.

\subsection{The graded complex}

For $Y\in\C^Q$ and $\eta\in Q$ set
$(Y\langle\eta\rangle)_\gamma=Y_{\gamma+\eta}$.
A shift of a module or comodule carries the same action or coaction,
with the underlying degrees shifted by this rule.
The normalized cochain spaces of degree $\eta$ are
\begin{equation}\label{eq:two-sided-complex}
 X^{p,q}(B)_\eta
 =\Hom_{\C^Q}(B_+^{\otimes p},B_+^{\otimes q}\langle\eta\rangle)
 \qquad(p,q\geq0),
\end{equation}
where $B_+^{\otimes0}=\mathbf1$.  We extend cochains by zero on unit
inputs and regard their values as lying in $B^{\otimes q}$.  Thus
a cochain in \eqref{eq:two-sided-complex} increases degree by $\eta$.
We have
\begin{equation}\label{eq:support}
 X^{p,q}(B)_\eta\ne0\quad\Longrightarrow\quad a_\eta\simeq\mathbf1,
\end{equation}
since the source in degree $\gamma$ and the unshifted target in degree
$\gamma+\eta$ are sums of copies of $a_\gamma$ and $a_{\gamma+\eta}$,
respectively.

We use the Hochschild differential $d_h$ with the diagonal actions
on $B^{\otimes q}$.  We take $d_v$ to be the negative of the
coHochschild differential with the diagonal coactions on
$B^{\otimes p}$.  For the zeroth tensor power the actions are given
by the counit and the coactions by the unit.  All tensor products of
algebras and coalgebras use the braiding.  We write $m,\Delta$ for
the structure maps of $B$ and $m^{(p)}$ for the iterated product
on the left-associated tensor power.  In particular, for
$f\in X^{p,0}(B)_\eta$ with $p\geq1$ and $s\in X^{1,1}(B)_\eta$,
\begin{align}
 d_v f&=(f\otimes m^{(p)}-m^{(p)}\otimes f)\circ\Delta_{B^{\otimes p}},
       \label{eq:braided-scalar}\\
 d_v s&=\Delta\circ s-(s\otimes\id+\id\otimes s)\circ\Delta.
       \label{eq:vertical-s}
\end{align}
For example, suppressing associativity constraints, we have
\[
 \Delta_{B\otimes B}=(\id\otimes c_{B,B}\otimes\id)\circ(\Delta\otimes\Delta).
\]
We give $X(B)_\eta$ total degree $p+q$ and differential
\begin{equation}\label{eq:totalization-sign}
 D|_{X^{p,q}}=d_h+(-1)^p d_v.
\end{equation}
We denote the cohomology in total degree $n$ by $H^n(X(B)_\eta)$.

The two axes of this complex behave differently under a change of
degree.  Since $\supp B_+\subset Q^+\setminus\{0\}$,
\begin{equation}\label{eq:negative}
 X^{0,q}(B)_\eta=0\quad (|\eta|<0),\qquad
 X^{p,0}(B)_\eta=0\quad (|\eta|>0).
\end{equation}
If $\eta$ has both positive and negative coordinates, neither axis
contributes.  A reflection can change the sign of $|\eta|$, so we
retain both axes in the comparison with extensions.

\subsection{Extensions of the tensor unit}

The bar resolution of the regular Hopf bimodule $B$ accounts for
the inputs of a cochain, and its cobar coresolution for the outputs.
Let
\[
 \mathscr H={}_B^B(\C^Q)_B^B,\qquad
 \mathscr N={}^{B}(\C^Q)^{B},\qquad
 \mathscr M={}_{B}(\C^Q)_{B}
\]
be, respectively, the categories of Hopf bimodules, bicomodules, and
bimodules.  The Hopf-bimodule compatibility uses the braiding of $\C^Q$.
The forgetful functors to $\mathscr N$ and $\mathscr M$ have adjunctions
\begin{equation}\label{eq:GS-free-cofree-adjunctions}
 \mathsf F:\mathscr N\rightleftarrows\mathscr H:U_{\mathscr N},
 \qquad
 U_{\mathscr M}:\mathscr H\rightleftarrows\mathscr M:\mathsf G.
\end{equation}
The object $\mathsf F(X)=B\otimes X\otimes B$ has the outer regular actions
and diagonal coactions.  The object $\mathsf G(Y)=B\otimes Y\otimes B$ has the
outer regular coactions and diagonal actions.

\begin{lemma}\label{lem:GS-free-cofree-acyclicity}
The categories $\mathscr N$, $\mathscr M$, and $\mathscr H$ have enough
injectives.  For $X\in\mathscr N$ and $Y\in\mathscr M$,
\begin{equation}\label{eq:GS-termwise-Ext-vanishing}
             \Ext^j_{\mathscr H}(\mathsf F(X),\mathsf G(Y))=0\qquad(j>0).
\end{equation}
\end{lemma}

\begin{proof}
Restriction to $1\otimes X\otimes1$ and application of the outer
counits give the adjunctions in \eqref{eq:GS-free-cofree-adjunctions}.
All four functors are exact, since exactness can be checked in
$\C^Q$ and tensoring is exact there.

The forgetful functors from $\mathscr N$ and $\mathscr M$ to $\C^Q$
have right adjoints.  For bicomodules one takes the cofree
bicomodule, and for bimodules one uses the duals of the two outer
$B$-factors.  In both cases the adjunction unit is injective, as
one sees by applying the outer counits or evaluating at the two
units.  The targets are injective because $\C^Q$ is semisimple and
the forgetful functors are exact.  Finite dimensionality of $B$
ensures that all these objects have finite support.

For $M\in\mathscr H$, embed $U_{\mathscr M}M$ in an injective
bimodule $I$.  The composite
$M\to\mathsf G(U_{\mathscr M}M)\to\mathsf G(I)$ is injective.
Indeed, the outer counits split the first map on underlying objects,
and $\mathsf G$ is exact.  Its target is injective by adjunction.

For \eqref{eq:GS-termwise-Ext-vanishing}, note that
$U_{\mathscr N}\mathsf G(Y)$ is cofree as a bicomodule on the underlying object
$Y$, hence injective in $\mathscr N$.
The functor $U_{\mathscr N}$ is exact, and it preserves injectives
because its left adjoint $\mathsf F$ is exact.  Thus it sends an
injective resolution of $\mathsf G(Y)$ to an injective resolution in
$\mathscr N$, and the first adjunction gives
\[
 \Ext^j_{\mathscr H}(\mathsf F(X),\mathsf G(Y))
  \simeq \Ext^j_{\mathscr N}(X,U_{\mathscr N}\mathsf G(Y))=0
       \quad(j>0).
\]
\end{proof}

\begin{lemma}\label{lem:two-sided-GS-Ext}
For all $\eta\in Q$ and $n\geq0$ there are isomorphisms
\begin{equation}\label{eq:two-sided-GS-Ext}
 H^n(X(B)_\eta)
  \simeq \Ext^n_{\mathscr H}(B,B\langle\eta\rangle)
  \simeq \Ext^n_{{}_B^B\YD(\C^Q)}
               (\mathbf1,\mathbf1\langle\eta\rangle).
\end{equation}
\end{lemma}

\begin{proof}
Take the bar resolution and the cobar coresolution of the regular
Hopf bimodule $B$.  Their terms are $\mathsf F(B^{\otimes p})$ and
$\mathsf G(B^{\otimes q})$, respectively.  In the bar resolution the faces
multiply adjacent factors and the degeneracies insert the unit.
In the cobar coresolution the cofaces apply the coproduct and the
codegeneracies apply the counit.  The bialgebra identities make these maps
Hopf-bimodule morphisms.  Quotient the bar complex by its degenerate
subcomplex and take the intersection of the codegeneracy kernels in
the cobar complex.  The resulting normalized complexes
$P_\bullet\to B$ and $B\to Q^\bullet$ have terms
\begin{equation}\label{eq:GS-resolution-terms}
 P_p=\mathsf F\bigl((B/\Bbbk1)^{\otimes p}\bigr),
 \qquad Q^q=\mathsf G(B_+^{\otimes q})\qquad(p,q\geq0).
\end{equation}
Here $B/\Bbbk1$ carries its quotient bicomodule structure and $B_+$
its ideal bimodule structure.  The alternating sums induce
Hopf-bimodule differentials on these normalized terms.
The augmentation and coaugmentation are multiplication and coproduct.
Unit insertion and counit contraction make the underlying
unnormalized augmented complexes exact.  Normalization preserves
exactness.  Compare the ordinary construction in
\cite[Section~3.4]{Taillefer2004}.

Applying the adjunctions to \eqref{eq:GS-resolution-terms} gives
\begin{equation}\label{eq:GS-reduced-Hom}
 \Hom_{\mathscr H}(P_p,Q^q\langle\eta\rangle)
 \simeq X^{p,q}(B)_\eta.
\end{equation}
In \eqref{eq:GS-reduced-Hom}, a map $u$ on the left gives the cochain
\[
 b\longmapsto
 (\varepsilon_B\otimes\id\otimes\varepsilon_B)
 \bigl(u(1\otimes\bar b\otimes1)\bigr),
 \qquad b\in B_+^{\otimes p},
\]
where $\bar b$ is the image of $b$ in $(B/\Bbbk1)^{\otimes p}$.
Here $B_+\to B/\Bbbk1$ is an isomorphism in $\C^Q$.
In $P_p$ we use the quotient bicomodule structure on $B/\Bbbk1$.

Restricting a Hopf bimodule map
to the two outer units turns the outer bar faces into the diagonal
actions.  Applying the outer counits turns the outer cobar cofaces
into the diagonal coactions.  The inner faces still multiply adjacent
inputs or split a single output.  This gives $d_h$ and, after reversing
the sign of the cobar differential, $d_v$ as above.  The two
differentials commute since they act by precomposition and
postcomposition.  In particular, $D^2=0$.

Take a Cartan--Eilenberg injective resolution of
$Q^\bullet\langle\eta\rangle$ and apply
$\Hom_{\mathscr H}(P_\bullet,-)$.  The resulting triple complex lies
in nonnegative degrees.  If we take cohomology first in the direction
of the injective resolution, Lemma~\ref{lem:GS-free-cofree-acyclicity}
leaves only $\Hom_{\mathscr H}(P_\bullet,Q^\bullet\langle\eta\rangle)$.
If we start with the bar differential, only bar degree zero remains,
since each target is injective.  We thus compute
$\Ext^\bullet_{\mathscr H}(B,B\langle\eta\rangle)$, as
$Q^\bullet$ is a coresolution of $B$.  Each total degree involves
only finitely many triples of indices, so both spectral sequences
converge.

For the second isomorphism in \eqref{eq:two-sided-GS-Ext} we use the equivalence between Hopf
bimodules and left-left Yetter--Drinfeld modules
\cite[Lemma~2.25]{LL}.  Idempotents split in $\C^Q$, and the
antipode of $B$ is bijective.  Indeed, on tensor powers its formula
is signed reversal by the braiding, which is invertible and descends
to a surjection on each finite-dimensional homogeneous quotient.
Taking right coinvariants sends $B$ to $\mathbf1$ and commutes with
the shifts, since the external degree contributes no braiding factor.
\end{proof}

\subsection{Partial dualization and the grading}

Let $U=(U_1,\ldots,U_\theta)$ be a tuple of one-dimensional
objects with finite-dimensional Nichols algebra
$B=\bB(\bigoplus_j U_j)$, graded by $\deg U_j=\alpha_j$.
The reflected algebra carries two gradings.  In the grading inherited
from partial dualization, $U_i^*$ has degree $-\alpha_i$.  In the
simple-root coordinates of the reflected tuple it has degree
$\alpha_i$.

At every tuple we use $a_\gamma$, $\vartheta$, $M$ and $N_i$
as in Section~\ref{sec:preliminaries}.  Put $a_{ii}=2$ and, for $j\ne i$, set
\[
 a_{ij}=-\max\{m\geq0\mid(\operatorname{ad}U_i)^m(U_j)\ne0\}.
\]
Here $(\operatorname{ad}U_i)(W)$ is the image of
$m\circ(\id-c_{B,B})$ on $U_i\otimes W$.  The maximum exists by
finite dimensionality.  Each nonzero iterated image is a line.
The reflected tuple $R_i(U)$ and the reflection $s_i$ are given by
\[
 R_i(U)_j=
 \begin{cases}
 U_i^*,&j=i,\\
 (\operatorname{ad}U_i)^{-a_{ij}}(U_j),&j\ne i,
 \end{cases}
 \qquad
 s_i(\alpha_j)=\alpha_j-a_{ij}\alpha_i.
\]
Denote the Nichols algebra of $R_i(U)$ by $B'$, graded by
$\deg R_i(U)_j=\alpha_j$ in its own coordinates.

Set $A_i=\bB(U_i)$ and $A_i^\vee=\bB(U_i^*)$.  The projection
$B\to A_i$ with its canonical section gives a Radford biproduct
$B\simeq K_i\#A_i$, where $K_i=B^{\operatorname{co}A_i}$
\cite[Lemma~2.27]{LL}.  The equalizers exist in $\C^Q$ and tensoring
is exact.  We grade the two factors of the Nichols pairing by
\begin{equation}\label{eq:signed-rank-one-degrees}
 \deg A_i(n)=n\alpha_i,
 \qquad
 \deg A_i^\vee(n)=-n\alpha_i.
\end{equation}

\begin{lemma}\label{lem:graded-partial-dualization}
With these degrees, the Nichols pairing induces an exact braided
monoidal equivalence
\begin{equation}\label{eq:Omega-i}
 \Omega_i:
 {}_{A_i}^{A_i}\YD(\C^Q)
 \xrightarrow{\ \sim\ }
 {}_{A_i^\vee}^{A_i^\vee}\YD(\C^Q)
\end{equation}
which preserves the degrees of the underlying objects.  It also induces an
exact braided monoidal equivalence
\begin{equation}\label{eq:partial-dualization-YD}
 {}_B^B\YD(\C^Q)\simeq
 {}_{\Omega_i(K_i)\#A_i^\vee}^{\Omega_i(K_i)\#A_i^\vee}\YD(\C^Q).
\end{equation}
Both equivalences commute with the shifts $\langle\eta\rangle$.
\end{lemma}

\begin{proof}
The nondegenerate Nichols pairing $A_i^\vee\otimes A_i\to\mathbf1$
pairs equal natural degrees, so it has degree zero in
\eqref{eq:signed-rank-one-degrees}.  By
\cite[Theorem~3.16 and Corollary~3.20]{LL}, the pairing gives
$\Omega_i$ over $\C$.  The rationality conditions are automatic
since $A_i$ and $A_i^\vee$ are finite-dimensional.
The action is induced by the original coaction via the pairing,
and the coaction by the original action via duality.  On a graded
object $Y$ the maps have the form
\[
 A_i^\vee(n)\otimes Y_\beta
 \longrightarrow Y_{\beta-n\alpha_i},
 \qquad
 Y_\beta\longrightarrow
 \bigoplus_{n\geq0}A_i^\vee(n)\otimes Y_{\beta+n\alpha_i}.
\]
The braidings and the square of the antipode in the construction
preserve degrees.  The tensor structure and the inverse functor
likewise have degree zero.  This gives \eqref{eq:Omega-i} and shows
that $\Omega_i$ commutes with shifts.

Apply the biproduct equivalence \cite[Lemma~2.26]{LL} in $\C^Q$.
It identifies \({}_B^B\YD(\C^Q)\) with
\({}_{K_i}^{K_i}\YD({}_{A_i}^{A_i}\YD(\C^Q))\).  Transport the
$K_i$-action and coaction by the tensor structure of $\Omega_i$.
Since $\Omega_i$ is braided, the transported maps satisfy the
Yetter--Drinfeld identity over $\Omega_i(K_i)$.  Applying the inverse
biproduct equivalence gives \eqref{eq:partial-dualization-YD}.
The biproduct functors use degree-zero structure maps and leave
the underlying graded module unchanged.  Thus the composite
commutes with shifts.  It is exact as an additive equivalence
of abelian categories.
\end{proof}

\begin{prop}\label{thm:graded-reflection-transport}
The reflected Nichols algebra $B'$ has the same dimension as $B$.
For every $\eta\in Q$ and $n\geq0$ there is an isomorphism
\begin{equation}\label{eq:reflection-Ext-transport}
 H^n(X(B)_\eta)\simeq H^n(X(B')_{s_i\eta}).
\end{equation}
\end{prop}

\begin{proof}
In rank at least two the reflection theorem
\cite[Lemma~4.13 and Theorem~4.14]{LL} gives a Hopf algebra isomorphism
\[
 \Theta_i:B'\xrightarrow{\ \sim\ }\Omega_i(K_i)\#A_i^\vee.
\]
In rank one this is the identification $B'=A_i^\vee$, since
$K_i=\mathbf1$.  In either case $\dim B'=\dim B$ by the biproduct
decompositions and the nondegenerate pairing.  In particular, we may
iterate the construction.

We determine the grading of $\Theta_i$ on generators.  In rank at
least two the identification in \cite[Theorem~4.14]{LL} uses the
isomorphism of \cite[Theorem~4.8]{LL}, which restricts to the
identity on the generating summands.  Thus
\[
 \deg\Theta_i(R_i(U)_j)
 =\begin{cases}
    -\alpha_i & (j=i),\\
    \alpha_j-a_{ij}\alpha_i & (j\ne i)
   \end{cases}
 =s_i(\alpha_j).
\]
The first case also covers rank one.  Since $s_i^2=\id$, regrading
the target by $((s_i)_*Y)_\beta=Y_{s_i^{-1}\beta}$ makes $\Theta_i$
a graded isomorphism.  This regrading is braided monoidal, and
\[
 (s_i)_*(Y\langle\eta\rangle)
 \simeq ((s_i)_*Y)\langle s_i\eta\rangle.
\]
By Lemma~\ref{lem:graded-partial-dualization},
\eqref{eq:partial-dualization-YD} commutes with shifts.
Composing it with the regrading and transport along $\Theta_i$
gives an exact braided monoidal equivalence from \({}_B^B\YD(\C^Q)\) to \({}_{B'}^{B'}\YD(\C^Q)\)
that sends $\mathbf1\langle\eta\rangle$ to
$\mathbf1\langle s_i\eta\rangle$.  Applying it to Yoneda extensions
and using Lemma~\ref{lem:two-sided-GS-Ext} proves
\eqref{eq:reflection-Ext-transport}.
\end{proof}

\subsection{The support of a reflected Nichols algebra}

To reverse the sign of the height it suffices to find a sequence
of reflections acting on $Q$ by the negative of a permutation.
For a tuple $U$ let $P_U$ denote the support of its Nichols algebra
in the simple-root coordinates at $U$.  We write $w:V\to U$ for a
sequence of reflections starting at the tuple $(V_1,\ldots,V_\theta)$
and also for its composite on $Q$.

\begin{lemma}\label{lem:opposite}
Starting at any tuple, there is a sequence $w$ of reflections and
a permutation $\sigma$ such that $w\alpha_j=-\alpha_{\sigma(j)}$
for all $j$.
\end{lemma}

\begin{proof}
For $U'=R_i(U)$ the biproduct decompositions and
\eqref{eq:signed-rank-one-degrees} give
\begin{equation}\label{eq:strings}
 P_U=\supp K_i+\{0,\ldots,N_i-1\}\alpha_i,\qquad
 s_i^{-1}P_{U'}=P_U-(N_i-1)\alpha_i.
\end{equation}
Indeed, $\Omega_i$ preserves the degrees of $K_i$ and the degrees
of the rank-one factor change sign.

Fix the starting tuple $V$.  Iterating \eqref{eq:strings} gives
$w^{-1}P_U=P_V-d_w$ for some $d_w\in P_V$, since $0\in P_U$.
Finiteness and nonemptiness of $P_V$ imply that $d_w$ is unique.
Choose $w$ for which the height $|d_w|$ is maximal.  Such a choice
exists since $d_w\in P_V$, even if one allows sequences of arbitrary
length.  Appending the reflection at $i$ gives
\[
 d_{s_iw}=d_w+(N_i-1)w^{-1}\alpha_i.
\]
Maximality and $N_i>1$ imply $|w^{-1}\alpha_i|\leq0$ for every $i$.

We claim that $w^{-1}Q^+\subseteq-Q^+$.  By \eqref{eq:strings},
$P_V=d_w+w^{-1}P_U$ is a union of strings of consecutive points
in the direction $w^{-1}\alpha_i$, each containing at least two points.
A string through $0$ contains $w^{-1}\alpha_i$ or its negative.
Since $P_V\subseteq Q^+$ and $w^{-1}\alpha_i\ne0$, the height
inequality implies $w^{-1}\alpha_i\in-Q^+$.

Apply the same string argument to $P_U=wP_V-wd_w$ at $0$.
For each $j$, either $w\alpha_j$ or $-w\alpha_j$ belongs to $Q^+$.
The former is impossible since $w^{-1}Q^+\subseteq-Q^+$.
Thus $-w$ and its inverse both preserve $Q^+$.  They permute its
indecomposable elements, which are the simple roots.
\end{proof}

\section{Vanishing of the third cohomology}\label{sec:third}

Consider a nonzero class in total degree three.  If its height
changes from negative to positive under a reflection at $i$,
only the $i$-th coordinate can have changed.  We shall see that, just before this reflection,
the degree either lies on the ray $-\mathbb N\alpha_i$ or determines
a minimal relation in which one generator occurs exactly once.
Throughout this section $V$ denotes the sum of the one-dimensional
objects at the current tuple and $B=\BV$.

\subsection{Minimal relations and primitive elements}

Let $I=I(V)$.  By a minimal relation of degree $d$ we mean a nonzero
element of $(I/(T^+I+IT^+))_d$.  We first treat cocycles whose only
components are the changes in multiplication and comultiplication.

\begin{lemma}\label{lem:least}
Suppose that $|\eta|\leq0$ and that a nonzero class in $H^3(X(B)_\eta)$
has a representative $\mu-\delta$ with $\mu\in X^{2,1}(B)_\eta$ and
$\delta\in X^{1,2}(B)_\eta$.  Then for some $t$ there is a minimal
relation of degree $d=\alpha_t-\eta$, with $|d|\geq2$ and
$a_d\simeq V_t$.
\end{lemma}

\begin{proof}
The equations $d_h\mu=0$, $d_v\mu=d_h\delta$ and $d_v\delta=0$
are the first-order associativity, compatibility and coassociativity
identities.  Over $R=\Bbbk[\tau]/(\tau^2)$ they make $B\otimes R$ a braided
bialgebra $B_\tau$ in $\C$ after extension of scalars, with product
$m_\tau=m+\tau\mu$ and coproduct $\Delta_\tau=\Delta+\tau\delta$.
Normalization fixes the unit and counit.  Since $|\eta|\leq0$ and
$B_+\otimes B_+$ starts in degree two, $\delta$ vanishes on $V$.
Hence the inclusion of $V$ induces a bialgebra map
$T(V)\otimes R\to B_\tau$ reducing to the Nichols projection.
Its first-order term has degree $\eta$, since each first-order
product uses $\mu$ exactly once.

If this map kills $I$, it factors through a map
$\psi=\id+\tau u:B\otimes R\to B_\tau$.  Its inverse is $\id-\tau u$,
and $u\in X^{1,1}(B)_\eta$ since $\psi$ preserves the unit and counit.
Comparing coefficients in
\[
 \psi\circ m=m_\tau\circ(\psi\otimes\psi),\qquad
 \Delta_\tau\circ\psi=(\psi\otimes\psi)\circ\Delta
\]
gives $\mu=-d_hu$ and $\delta=-d_vu$.  Then
$\mu-\delta=D(-u)$, a contradiction.

Choose the least tensor degree $r$ in which $I$ has nonzero image,
and a homogeneous relation of degree $d$ there with image $\tau b\ne0$.
In degree $r$ the map kills $T^+I+IT^+$, so the relation is minimal.
Its reduced coproduct lies in $I\otimes T(V)+T(V)\otimes I$ with
both tensor degrees less than $r$.  Its image is therefore zero.
Comparing coefficients of $\tau$ gives
$\Delta b=b\otimes1+1\otimes b$.  Thus $b\in P(B)=V$, and
$d+\eta=\alpha_t$ for some $t$.  By \eqref{eq:support},
$a_d\simeq V_t$.
\end{proof}

\begin{lemma}\label{lem:oneletter}
A minimal relation supported on $i$ alone has degree $N_i\alpha_i$.
If $i\ne j$ and there is a minimal relation of degree
$n\alpha_i+\alpha_j$, $n\geq1$, then
\begin{equation}\label{eq:serre}
 n<N_i,\qquad n=1-a_{ij},\qquad M_{ij}=q_{ii}^{1-n},
 \qquad \vartheta(n\alpha_i+\alpha_j)=q_{ii}^{n}q_{jj}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:lattice-strictification} we may calculate in the
category with bicharacter $\chi$.  This equivalence also preserves
the images defining $a_{ij}$.  Write $x=x_i$, $y=x_j$, $N=N_i$,
$q=q_{ii}$ and $u=\chi(\alpha_i,\alpha_j)$.  The rank-one algebra
$\Bbbk[x]/(x^N)$ gives the first assertion.

In $T(V)$ put $y_0=y$ and $y_{r+1}=xy_r-q^r u y_r x$.  We use the
same notation for the images in $B$.  To determine when $y_r$ first
vanishes, write the component of $\Delta b$ of right degree one as
$\sum_k\partial_k(b)\otimes x_k$.  Multiplication in the braided
tensor product gives
\[
 \partial_k(bc)=b\partial_k(c)+\chi(\alpha_k,\deg c)\partial_k(b)c
\]
for homogeneous $b,c$.  In $\partial_i(y_{r+1})$ the two terms in
$q^r u y_r$ cancel, so $\partial_i(y_r)=0$ by induction.  Moreover
$\partial_j(y_{r+1})=x\partial_j(y_r)-q^rM_{ij}\partial_j(y_r)x$.
It follows that
\[
 \partial_j(y_r)=\prod_{\ell=0}^{r-1}(1-q^\ell M_{ij})x^r,
 \qquad \partial_k(y_r)=0\quad(k\ne j).
\]

These derivatives detect vanishing in $B_+$, since their common
kernel there is zero.
Indeed, write $\Delta_{a,b}$ for the component of the coproduct
in total degrees $(a,b)$.  We prove that $\Delta_{s-1,1}$ is injective
by induction on $s$, the case $s=1$ being clear.  For $1<b<s$,
coassociativity gives
\[
 (\id\otimes\Delta_{b-1,1})\circ\Delta_{s-b,b}
 =(\Delta_{s-b,b-1}\otimes\id)\circ\Delta_{s-1,1}.
\]
By induction a vector in $\ker\Delta_{s-1,1}$ has zero reduced
coproduct.  There are no primitive elements of degree $s>1$.

Consequently $y_r=0$ precisely when $\partial_j(y_r)=0$.
Since $y_r$ spans $(\operatorname{ad}V_i)^r(V_j)$ in $B$, the
least $k$ for which $y_k=0$ in $B$ satisfies
\[
 k=\min\bigl(\{N\}\cup\{r\geq1\mid q^{r-1}M_{ij}=1\}\bigr)=1-a_{ij}.
\]
We next show that $x^N$ and $y_k$ generate all relations among
words in $x,y$ with one occurrence of $y$.  Modulo these two
relations, repeated use of $xy_r=y_{r+1}+q^r u y_rx$ writes each
such word as a linear combination of $y_rx^s$ with $r<k$ and $s<N$.
In a homogeneous dependence among their images in $B$, choose the
largest $s$ with a nonzero coefficient.  Since $r+s$ is fixed,
there is only one such term.  Applying $\partial_i^s$ kills all
other terms, whereas
\[
 \partial_i^s(y_rx^s)=(s)_q!\,y_r\ne0,
 \qquad (s)_q!=\prod_{\ell=1}^s(1+q+\cdots+q^{\ell-1}).
\]
This proves independence.

If $k=N$, left and right multiplication by $x$ commute in $T(V)$,
so
\[
 y_N=\prod_{\ell=0}^{N-1}(L_x-q^\ell u R_x)y=x^Ny-u^Nyx^N.
\]
In this case $y_N$ is redundant.  A minimal relation with one $y$
therefore requires $n=k<N$, which gives $M_{ij}=q^{1-n}$.
Finally $\vartheta(n\alpha_i+\alpha_j)=q^{n^2}q_{jj}M_{ij}^n=q^nq_{jj}$.
\end{proof}

\subsection{Degrees on a simple root ray}

To apply Lemma~\ref{lem:least} in degree $-n\alpha_i$ we must first
remove the scalar component.  In this degree it suffices to compute
the bar cohomology of $\bB(V_i)$.

\begin{lemma}\label{lem:ray}
For every $i$ and $n\geq1$ we have $H^3(X(B)_{-n\alpha_i})=0$.
\end{lemma}

\begin{proof}
Suppose that a nonzero class exists.  By \eqref{eq:support},
$a_{n\alpha_i}\simeq\mathbf1$.  The column $p=0$ vanishes.
In the scalar row $q=0$ every input has degree supported on $i$,
since the degrees add to $n\alpha_i$.  The shifted target
$\mathbf1\langle-n\alpha_i\rangle$ belongs to $\mathcal P_Q$.
Fix an identification $a_{n\alpha_i}\simeq\mathbf1$.
Lemma~\ref{lem:lattice-strictification} then identifies this row
with the dual of the degree-$n\alpha_i$ part of the normalized bar
complex of $\Bbbk[x]/(x^{N_i})$.  Indeed, the equivalence transports
multiplication and augmentation, and every functional on that
homogeneous part defines a morphism to the shifted line.

In a minimal graded free resolution of the trivial module the maps
alternate between multiplication by $x$ and by $x^{N_i-1}$,
starting with $x$.  The annihilators $(x^{N_i-1})$ and $(x)$
give exactness, also when $N_i=2$.  The first four free generators
have degrees $0,\alpha_i,N_i\alpha_i,(N_i+1)\alpha_i$.
Applying $\Hom(-,\Bbbk)$ kills all differentials, so the only
possible value of $n$ in horizontal cohomological degree three
is $N_i+1$.  But
\[
 \vartheta((N_i+1)\alpha_i)=q_{ii}^{(N_i+1)^2}=q_{ii}\ne1.
\]
Since $a_{n\alpha_i}\simeq\mathbf1$, this rules out $n=N_i+1$.
The $(3,0)$-component of our cocycle is horizontally closed, hence
equal to $d_hf$ for some $f\in X^{2,0}(B)_{-n\alpha_i}$.
Subtracting $Df=d_hf+d_vf$ kills the scalar component and leaves
a representative in bidegrees $(2,1)$ and $(1,2)$.

Lemma~\ref{lem:least} now gives a minimal relation of degree
$d=n\alpha_i+\alpha_t$ with $a_d\simeq V_t$.  If $t=i$, then
$d=N_i\alpha_i$ by Lemma~\ref{lem:oneletter}, so $\vartheta(d)=1$.
If $t\ne i$, then \eqref{eq:serre} gives
$\vartheta(d)=q_{ii}^n q_{tt}\ne q_{tt}$.  Both cases contradict
$\vartheta(d)=q_{tt}\ne1$.
\end{proof}

\subsection{The change of sign of the height}

For a degree with coordinates of both signs, the relation in
Lemma~\ref{lem:least} restricts the number of positive coordinates
at negative height.  A sequence of reflections gives the corresponding
restriction at positive height.

\begin{lemma}\label{lem:signs}
Suppose $H^3(X(B)_\eta)\ne0$.  Then $|\eta|\ne0$.  If $\eta$ has
both positive and negative coordinates, the following hold.
\begin{enumerate}
\item[\textnormal{(i)}] If $|\eta|<0$, exactly one coordinate is
positive and equals $1$, and at least two are negative.
\item[\textnormal{(ii)}] If $|\eta|>0$, exactly one coordinate is
negative and equals $-1$, and at least two are positive.
\end{enumerate}
\end{lemma}

\begin{proof}
At height zero both axes vanish in total degree three.  A nonzero
class would give a minimal relation of height one by
Lemma~\ref{lem:least}.  Thus $|\eta|\ne0$.

If $\eta$ has both signs, the axes again vanish.  At negative
height Lemma~\ref{lem:least} gives $\eta=\alpha_t-d$ with
$d\in Q^+$ and $a_d\simeq V_t$.  A positive coordinate forces
$d_t=0$, so $\eta_t=1$ is the only positive coordinate.  If $d$
were supported at a single vertex $j$, Lemma~\ref{lem:oneletter}
would give $d=N_j\alpha_j$ and $\vartheta(d)=1$, contradicting
$\vartheta(d)=q_{tt}\ne1$.  This proves \textup{(i)}.

For positive height, transport the class by the sequence in
Lemma~\ref{lem:opposite} using \eqref{eq:reflection-Ext-transport}.
The new degree has the coordinates of $-\eta$ in some order.
Applying \textup{(i)} to it gives \textup{(ii)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vanishing}]
In rank zero the complex is concentrated in bidegree $(0,0)$.
In positive rank suppose that some homogeneous class in total
degree three is nonzero.  Its height is nonzero by Lemma~\ref{lem:signs}.
By Lemma~\ref{lem:opposite} and Proposition~\ref{thm:graded-reflection-transport}
we may assume that its height is negative.  Transport the class
along a sequence as in Lemma~\ref{lem:opposite}.  Its final height
is positive and no intermediate height is zero.  Denote the degrees
immediately before and after the first change of sign by $\eta$
and $\eta'$, respectively.  Then
\[
 \eta'=s_i\eta,\qquad |\eta|<0<|\eta'|,\qquad
 \eta'_j=\eta_j\quad(j\ne i).
\]

If $\eta\in-Q^+$, only the $i$-th coordinate of $\eta'$ can be
positive.  Lemma~\ref{lem:signs}\textup{(ii)} excludes mixed signs
in $\eta'$, so $\eta'\in Q^+$.  All unchanged coordinates must be
zero.  This gives $\eta=-n\alpha_i$ for some $n\geq1$, contrary to
Lemma~\ref{lem:ray}.

Otherwise $\eta$ has both signs, hence at least two negative
coordinates by Lemma~\ref{lem:signs}\textup{(i)}.  At least one
remains negative in $\eta'$, so \textup{(ii)} applies there.
The $i$-th coordinate must change from negative to positive,
leaving precisely one positive coordinate $1$ and one negative
coordinate $-1$ unchanged.  Thus for distinct $i,j,t$ we have
\[
 \eta=\alpha_t-n\alpha_i-\alpha_j,\qquad n\geq1.
\]
Since $\eta_t$ is the unique positive coordinate,
Lemma~\ref{lem:least} gives a minimal relation of degree
$\alpha_t-\eta=n\alpha_i+\alpha_j$ and an isomorphism
$V_i^{\otimes n}\otimes V_j\simeq V_t$.
Set $q=q_{ii}$, $b=q_{jj}$ and $m=n-1$.  Lemma~\ref{lem:oneletter}
gives $m=-a_{ij}$ and $q^{m+1}\ne1$.  Since $M$ is a bicharacter,
$M_{it}=q^{2n}M_{ij}$ and $M_{jt}=M_{ij}^n b^2$.  The generalized
Dynkin diagram on the three vertices is therefore given by
\begin{equation}\label{eq:triangle}
 (q_{ii},q_{jj},q_{tt})=(q,b,q^{m+1}b),\qquad
 (M_{ij},M_{it},M_{jt})=(q^{-m},q^{m+2},q^{-m(m+1)}b^2).
\end{equation}

The Nichols algebra of $V_i\oplus V_j\oplus V_t$ embeds in $B$.
By Lemma~\ref{lem:lattice-strictification} it gives a finite-dimensional
Nichols algebra of ordinary diagonal type with diagram
\eqref{eq:triangle}.  These are precisely the labels of diagram~(74)
in Angiono's proof of Proposition~4.1
\cite[Cases~I--IV, pp.~42--44]{Angiono13}.  Angiono obtains this diagram from a nonzero quantum Serre
element.  The part of his argument that excludes the diagram
from the list of finite arithmetic root systems uses only its
vertex and edge labels.
Indeed, $m=-a_{ij}$ and $m+1<N_i$ by \eqref{eq:serre}, so
$q^mM_{ij}=1$ and $q^{m+1}\ne1$ as required there.  For $m=0$ the relation has degree $\alpha_i+\alpha_j$, so
\eqref{eq:serre} also gives $a_{ji}=0$.  If in addition $q=-1$,
we may interchange $i$ and $j$, since $q=b=-1$ would give $q_{tt}=1$.  This contradiction proves the graded vanishing.

Finally, each ungraded cochain space in $\C$ is the finite direct
sum of the spaces in \eqref{eq:two-sided-complex} over the possible
degrees $\eta$.  The differential preserves this decomposition.  Applying
the proof of Lemma~\ref{lem:two-sided-GS-Ext} in $\C$ gives
\[
 \Ext^3_{{}_B^B\YD(\C)}(\mathbf1,\mathbf1)
 \simeq\bigoplus_{\eta\in Q}H^3(X(B)_\eta)=0.
 \qedhere
\]
\end{proof}

\section{Normalization over the coradical}\label{sec:deformation-complexes}

To apply Theorem~\ref{thm:vanishing}, we must turn the corrections
to the structure maps of $H=B\#_\omega S$ into cochains on $B$.
After transporting a lifting to the filtered vector space $H$,
the projection $\pi:H\to S$ need no longer preserve the product
or coproduct.  Even when it preserves both, the reassociator may
vary on triples with an entry in $S$.  We remove these terms before
passing to right coinvariants.

Write $m_0,\Delta_0$ for the multiplication and coproduct of $H$, and
put $\Phi_0=\omega\circ\pi^{\otimes3}$.  In this section degree refers
to the Nichols grading, with $\Bbbk$ and $S$ in degree zero and tensor
powers graded by total degree.  Fix $r>0$.  Over
$R=\Bbbk[\tau]/(\tau^2)$ consider a coquasi--bialgebra structure
\begin{equation}\label{eq:first-order-actual-structure}
 m_\tau=m_0+\tau\mu,\qquad
 \Delta_\tau=\Delta_0+\tau\delta,\qquad
 \Phi_\tau=\Phi_0+\tau\varphi
\end{equation}
on $H\otimes R$ with the original unit and counit and the given
structure on $S\otimes R$.  Write $H_\tau$ for this
coquasi--bialgebra.  Over $R$ we suppress extension of scalars
and take duals over $R$.  Each of $\mu,\delta,\varphi$ has
degree $-r$.  In particular, $\varphi$ can be nonzero only in total input
degree $r$.

\subsection{Changes of coordinates and gauges}

We use changes of coordinates $T_\tau=\id+\tau s$ and gauges
$F_\tau=\varepsilon^{\otimes2}+\tau f$ satisfying
\begin{equation}\label{eq:allowed-first-order-changes}
 s|_S=0,\qquad \varepsilon\circ s=0,\qquad
 f(1,a)=f(a,1)=0,\qquad f|_{S\otimes S}=0.
\end{equation}
Both $s$ and $f$ have degree $-r$.  In particular, a normalized
$f$ factors through $(H/\Bbbk1)^{\otimes2}$.  It may still be
nonzero on $S\otimes\ker\pi$ or $\ker\pi\otimes S$.

\begin{lemma}\label{lem:actual-coordinate-gauge-action}
Pullback by $T_\tau$ changes the coefficients $\mu,\delta,\varphi$
in \eqref{eq:first-order-actual-structure} by
\begin{equation}\label{eq:actual-coordinate-action}
\begin{aligned}
 \dot m_s&=m_0\circ(s\otimes\id+\id\otimes s)-s\circ m_0,\\
 \dot\Delta_s&=\Delta_0\circ s-(s\otimes\id+\id\otimes s)\circ\Delta_0,\\
 K_{\Phi_0}(s)&=\Phi_0\circ(s\otimes\id\otimes\id
              +\id\otimes s\otimes\id+\id\otimes\id\otimes s).
\end{aligned}
\end{equation}
The gauge $F_\tau$ leaves the coproduct
unchanged and contributes
\begin{equation}\label{eq:actual-gauge-action}
\begin{aligned}
 \dot m_f(a,b)
  &=f(a_1,b_1)m_0(a_2,b_2)-m_0(a_1,b_1)f(a_2,b_2),\\
 \dot\Phi_f
  &=\bigl(\varepsilon\otimes f+f\circ(\id\otimes m_0)\bigr)*\Phi_0
    -\Phi_0*\bigl(f\circ(m_0\otimes\id)+f\otimes\varepsilon\bigr).
\end{aligned}
\end{equation}
The combined change of $(\mu,\delta,\varphi)$ is
$(\dot m_s+\dot m_f,\dot\Delta_s,K_{\Phi_0}(s)+\dot\Phi_f)$.
\end{lemma}

\begin{proof}
In the pullback the three maps are
\[
 T_\tau^{-1}\circ m_\tau\circ T_\tau^{\otimes2},\qquad
 (T_\tau^{-1})^{\otimes2}\circ\Delta_\tau\circ T_\tau,\qquad
 \Phi_\tau\circ T_\tau^{\otimes3}.
\]
Substituting $T_\tau^{-1}=\id-\tau s$ gives
\eqref{eq:actual-coordinate-action}.
For the gauge, substitute
$F_\tau^{-1}=\varepsilon^{\otimes2}-\tau f$ in
\eqref{eq:gauge-multiplication-prelim}--\eqref{eq:gauge-associator}.
Since $\tau^2=0$, products of first-order corrections vanish, so the
contributions add when both operations are performed.
\end{proof}

Since $\Phi_0=\omega\circ\pi^{\otimes3}$, the term $K_{\Phi_0}(s)$
vanishes if $\pi\circ s=0$.  The weaker condition $s|_S=0$ does
not suffice.

\begin{rmk}\upshape\label{rmk:semion-coordinate-test}
Take $V=L=\Bbbk x$ as in Remark~\ref{rmk:semion-prelim} and write
$x$ for $x\#1$ in $H$.  Define $s(x)=1-g$ and let $s$ vanish on the remaining
homogeneous basis vectors.  Then $s|_S=0$, $\varepsilon\circ s=0$, and $s^2=0$.
Nevertheless,
\[
 K_{\Phi_0}(s)(x,g,g)=\omega(1,g,g)-\omega(g,g,g)=2.
\]
Likewise, the scalar cochain with $f(x,g)=1$ and zero on the other
basis pairs satisfies \eqref{eq:allowed-first-order-changes} but
does not factor through $(H/S)^{\otimes2}$.
\end{rmk}

\subsection{The projection and the coactions}

The two conditions on $\pi$ have different dual formulations.
For $\pi$ to preserve coproducts, its dual must embed $S^*$ as a
subalgebra of $H_\tau^*$.  For $\pi$ to preserve products, this
embedding must also preserve coproducts.  We obtain the first
condition by a change of coordinates and the second by a gauge.

\begin{lemma}\label{lem:projection-normalization}
By changes satisfying \eqref{eq:allowed-first-order-changes}, the
structure \eqref{eq:first-order-actual-structure} can be arranged so that
\begin{equation}\label{eq:fixed-projection}
 (\pi\otimes\pi)\circ\Delta_\tau=\Delta_S\circ\pi,
 \qquad \pi\circ m_\tau=m_S\circ(\pi\otimes\pi).
\end{equation}
Both corrections can be chosen of degree $-r$.
\end{lemma}

\begin{proof}
Since $H$ is finite-dimensional, the deformed coproduct gives
an associative multiplication
$a\cdot_\tau b=ab+\tau\nu(a,b)$ on
$H^*\otimes R$.  Identify $S^*=\Bbbk^G$ with its
image under $\pi^*$.  Write $e_g$ for the orthogonal idempotents of $S^*$, and put
\[
 \ell(a)=\sum_{g\in G}e_g\nu(e_g,a)\qquad(a\in S^*).
\]
The coefficient of $\tau$ in associativity is
\[
 a\nu(b,c)-\nu(ab,c)+\nu(a,bc)-\nu(a,b)c=0.
\]
Substitute $(e_g,a,b)$, multiply on the left by $e_g$, and sum over $g$.
For $a,b\in S^*$, the identities $e_ga=a(g)e_g$ give
\begin{equation}\label{eq:idempotent-lifting-coboundary}
 \nu(a,b)=a\ell(b)-\ell(ab)+\ell(a)b.
\end{equation}
Set $j_\tau(a)=a-\tau\ell(a)$.  Then
\eqref{eq:idempotent-lifting-coboundary} gives
$j_\tau(a)\cdot_\tau j_\tau(b)=j_\tau(ab)$, so
$j_\tau:S^*\to H_\tau^*$ is an algebra homomorphism.  It is unital
because $\nu(a,1)=0$.

Since $\Delta_\tau$ is unchanged on $S$, restriction
$H_\tau^*\to S^*$ is an algebra map and $\nu(a,b)$ vanishes on $S$.
Thus $\ell(a)$ vanishes there as well, so $j_\tau$ is a section
of restriction.
Dualizing gives a counital coalgebra retraction
$\pi_\tau=\pi+\tau p:H_\tau\to S$, where $p|_S=0$ and
$\varepsilon_S\circ p=0$.  Regard $p$ as a map into $S\subset H$ and take
$T_\tau=\id-\tau p$.  Since $\pi_\tau\circ T_\tau=\pi$, the full pullback
makes $\pi$ a coalgebra map.  This also pulls back the reassociator,
with the contribution in \eqref{eq:actual-coordinate-action}.

To make $\pi$ multiplicative, pass to the quasi--bialgebra
$H_\tau^*$, in which $S^*$ is now a
subalgebra.  We use a gauge to make this inclusion preserve coproducts.
In the tensor-square algebra of $H_\tau^*$ put
\[
 P_g=\Delta_{H_\tau^*}(e_g),\qquad
 Q_g=\sum_{ab=g}e_a\otimes e_b,\qquad
 U=\sum_gQ_gP_g.
\]
Both $(P_g)_g$ and $(Q_g)_g$ are complete orthogonal systems of
idempotents, and $P_g\equiv Q_g\pmod\tau$.  Hence $U\equiv1\pmod\tau$
is invertible and
\begin{equation}\label{eq:projection-idempotent-conjugation}
 UP_g=Q_gU,\qquad U\Delta_{H_\tau^*}(e_g)U^{-1}=Q_g.
\end{equation}
Moreover,
\[
 (\varepsilon_{H^*}\otimes\id)(U)
   =\sum_ge_g^2=1
   =(\id\otimes\varepsilon_{H^*})(U).
\]
If $q:H_\tau^*\to S^*$ is restriction, then
$(q\otimes q)(P_g)=Q_g=(q\otimes q)(Q_g)$, so
$(q\otimes q)(U)=1$.  The functional on $H\otimes H$ corresponding to
$U$ is therefore a normalized gauge trivial on $S\otimes S$.
Equation~\eqref{eq:projection-idempotent-conjugation}, dualized, proves
the second identity of \eqref{eq:fixed-projection}.  A gauge does not
change the first identity.

For $a,b\in S^*$ the functional $\nu(a,b)$ is supported in degree
$r$ because $\delta$ has degree $-r$.  The same holds for $\ell(a)$,
so $p$ vanishes outside degree $r$.  After the pullback, the
coefficient of $\tau$ in $P_g$ is supported in total degree $r$.
Since each $Q_g$ has degree zero and $\sum_g Q_g^2=1$ in the
deformed tensor square, $U-1=\sum_g Q_g(P_g-Q_g)$ has the same
support restriction.
\end{proof}

\begin{lemma}\label{lem:coaction-normalization}
After \eqref{eq:fixed-projection} has been arranged, a further coordinate
change can be chosen to fix $S$ and $\pi$ and to make
\begin{equation}\label{eq:fixed-bicoactions}
 (\pi\otimes\id)\circ\Delta_\tau=(\pi\otimes\id)\circ\Delta_0,
 \qquad
 (\id\otimes\pi)\circ\Delta_\tau=(\id\otimes\pi)\circ\Delta_0.
\end{equation}
It preserves \eqref{eq:fixed-projection}, and its first-order term
has degree $-r$.
\end{lemma}

\begin{proof}
Since $\pi$ is a coalgebra map, the two maps on the left define
commuting $S$-coactions.  Let
$P_{g,h}^{\tau}$ be their simultaneous homogeneous projections, and let
$P_{g,h}^0$ denote the projections for $\Delta_0$.  Put
\[
 T_\tau=\sum_{g,h\in G}P_{g,h}^{\tau}\circ P_{g,h}^0.
\]
Orthogonality of the projections gives $T_\tau\equiv\id\pmod\tau$ and
$P_{g,h}^{\tau}\circ T_\tau=T_\tau\circ P_{g,h}^0$.  Thus $T_\tau$ is invertible
and is an isomorphism from the base $S$-bicomodule structure to the
deformed one.  Both structures coincide on $S$, so $T_\tau|_S=\id$.
Since $\pi$ is a morphism to the regular $S$-bicomodule for both
structures, one has
$\pi\circ P_{g,h}^\tau=\pi\circ P_{g,h}^0$ and hence $\pi\circ T_\tau=\pi$.
In particular, writing $T_\tau=\id+\tau s$ gives
$s|_S=0$, $\pi\circ s=0$, and $\varepsilon\circ s=0$.

Pulling back by $T_\tau$ gives \eqref{eq:fixed-bicoactions}.
The identities $\pi\circ T_\tau=\pi=\pi\circ T_\tau^{-1}$ also preserve both
identities in \eqref{eq:fixed-projection}.  Each coaction has a correction of degree $-r$, so the same holds for
the projections and hence for $T_\tau$.
\end{proof}

Write $H=\bigoplus_{g,h\in G}H_{g,h}$ for the fixed bigrading.
For $a\in H_{g,h}$ we have
\begin{equation}\label{eq:fixed-bigrading}
 (\pi\otimes\id)(\Delta_\tau(a))=g\otimes a,\qquad
 (\id\otimes\pi)(\Delta_\tau(a))=a\otimes h.
\end{equation}
For a homogeneous $a$, denote its two degrees by $g_a,h_a$.
Multiplication preserves this $G\times G$-grading, since it is a coalgebra
map and $\pi$ preserves multiplication.

\subsection{The reassociator and Hochschild cohomology}

The two coactions in \eqref{eq:fixed-bigrading} determine the factors
of $\omega$ in quasi-associativity.  Let
$\mathcal D$ be the category of finite-dimensional $G\times G$-graded
vector spaces whose
associativity constraint on homogeneous tensors is multiplication by
\begin{equation}\label{eq:bigraded-associator}
 \kappa(a,b,c)=
 \frac{\omega(h_a,h_b,h_c)}{\omega(g_a,g_b,g_c)}.
\end{equation}
This quotient of the two pullbacks of $\omega$ is a normalized
$3$-cocycle on $G\times G$.
An expression such as $\kappa(ab,c,d)$ means evaluation on the products
of the indicated degrees, whether or not $ab$ is nonzero.  In this
subsection, products without a subscript are taken with $m_0$, and tensor
powers are left associated.

The base multiplication makes $H$ an algebra object in $\mathcal D$.
Indeed, the fixed coactions reduce \eqref{eq:coquasi-associativity} to
\begin{equation}\label{eq:bigraded-associativity}
                         (ab)c=\kappa(a,b,c)a(bc).
\end{equation}
The subalgebra $S$ is supported on the diagonal subgroup, where
$\kappa=1$, and $\pi:H\to S$ is an algebra map in $\mathcal D$.
We regard $S$ as an $H$-bimodule via $\pi$.

We now convert $\varphi$ into a cochain with values in $S$.
Apply $\pi$ to \eqref{eq:coquasi-associativity} for the deformed
structure.  The terms involving $\Phi_0$ cancel by
\eqref{eq:fixed-projection}.  In the two remaining terms
\eqref{eq:fixed-bigrading} gives
\begin{equation}\label{eq:scalar-degree-support}
 (g_ag_bg_c-h_ah_bh_c)\varphi(a,b,c)=0.
\end{equation}
Thus $\varphi$ is supported on triples whose total bidegree lies
on the diagonal.  Since left convolution by $\Phi_0^{-1}$ divides
a homogeneous value by $\omega(g_a,g_b,g_c)$, the formula
\begin{equation}\label{eq:scalar-logarithmic-conversion}
 \widehat\varphi(a,b,c)
   =\frac{\varphi(a,b,c)}{\omega(g_a,g_b,g_c)}\,g_ag_bg_c
\end{equation}
defines a morphism $H^{\otimes3}\to S$ in $\mathcal D$.
On the support in \eqref{eq:scalar-degree-support} one can equally
use the product $h_ah_bh_c$ of the right degrees.

\begin{lemma}\label{lem:scalar-Hochschild-cocycle}
The map $\widehat\varphi$ is a normalized Hochschild $3$-cocycle of the
algebra object $H$ in $\mathcal D$, with coefficients in $S$.
If $\widehat f:H\otimes H\to S$ is a normalized morphism in
$\mathcal D$ and $f=\varepsilon_S\circ\widehat f$, the gauge
$\varepsilon^{\otimes2}+\tau f$ preserves
\eqref{eq:fixed-projection} and \eqref{eq:fixed-bicoactions}, and acts
on $\widehat\varphi$ by
\begin{equation}\label{eq:scalar-Hochschild-gauge}
                \widehat\varphi\longmapsto\widehat\varphi+d\widehat f.
\end{equation}
\end{lemma}

\begin{proof}
With all tensors left associated, the Hochschild coboundaries in degrees
two and three are
\begin{gather}
 (d\widehat f)(a,b,c)
  =\kappa(a,b,c)\pi(a)\widehat f(b,c)-\widehat f(ab,c)
   +\kappa(a,b,c)\widehat f(a,bc)-\widehat f(a,b)\pi(c),
      \label{eq:bigraded-Hochschild-two}\\
 \begin{aligned}
 (d\widehat\varphi)(a,b,c,d)
  ={}&\kappa(a,b,c)\kappa(a,bc,d)\pi(a)\widehat\varphi(b,c,d)
       -\widehat\varphi(ab,c,d)\\
     &+\kappa(a,b,c)\widehat\varphi(a,bc,d)
       -\kappa(ab,c,d)\widehat\varphi(a,b,cd)
       +\widehat\varphi(a,b,c)\pi(d).
 \end{aligned}\label{eq:bigraded-Hochschild-three}
\end{gather}
The first term of \eqref{eq:bigraded-Hochschild-three} acquires its
two factors of $\kappa$ when we reassociate $((ab)c)d$ to
$a((bc)d)$.  The algebra and bimodule identities give the usual
cosimplicial identities, so $d$ preserves normalization and $d^2=0$.

Because $\pi$ preserves both $m_\tau$ and $\Delta_\tau$, the
pullback $\Phi_0$ itself satisfies the pentagon for these deformed
maps.  Subtract its pentagon from that of $\Phi_\tau$.  At order
$\tau$ this cancels all variations of the product and coproduct.
Each remaining term contains one occurrence of $\varphi$.

Take the right side of \eqref{eq:coquasi-pentagon} minus the left,
multiply by $g_ag_bg_cg_d$ and divide by the common scalar
\[
 \omega(g_a,g_b,g_cg_d)\omega(g_ag_b,g_c,g_d).
\]
For instance, replacing the middle factor on the right by
$\varphi$ gives, before rescaling,
\[
 \omega(g_b,g_c,g_d)\,\varphi(a,bc,d)\,\omega(h_a,h_b,h_c).
\]
The cocycle identity rewrites the common scalar as
$\omega(g_b,g_c,g_d)\omega(g_a,g_bg_c,g_d)\omega(g_a,g_b,g_c)$.
Thus this term becomes $\kappa(a,b,c)\widehat\varphi(a,bc,d)$.
For the two outer terms use $\pi(a)=\varepsilon(a)g_a$ and
$\pi(d)=\varepsilon(d)g_d$.  In the order of the faces of
\eqref{eq:bigraded-Hochschild-three} the five coefficients are
\[
 \kappa(a,b,c)\kappa(a,bc,d),\quad -1,\quad
 \kappa(a,b,c),\quad-\kappa(ab,c,d),\quad1.
\]
This gives $d\widehat\varphi=0$.  Normalization follows from
that of $\varphi$.

For the gauge, observe that $f(a,b)\ne0$ implies $g_ag_b=h_ah_b$ because
$\widehat f$ is a morphism in $\mathcal D$.  The fixed coactions therefore
give
\[
 f(a_1,b_1)\pi(a_2b_2)
   =f(a,b)h_ah_b
   =g_ag_bf(a,b)
   =\pi(a_1b_1)f(a_2,b_2).
\]
By \eqref{eq:actual-gauge-action}, the projection of the multiplication
is unchanged.  A gauge leaves the coproduct, and hence both coactions,
unchanged as well.  The scalar part of the same gauge formula is
\begin{equation}\label{eq:raw-gauge-scalar-conversion}
 \frac{\dot\Phi_f(a,b,c)}{\omega(g_a,g_b,g_c)}
 =\kappa(a,b,c)\bigl(\varepsilon(a)f(b,c)+f(a,bc)\bigr)
     -f(ab,c)-f(a,b)\varepsilon(c).
\end{equation}
Multiplying by $g_ag_bg_c$ gives
\eqref{eq:bigraded-Hochschild-two} and proves
\eqref{eq:scalar-Hochschild-gauge}.
\end{proof}

\subsection{Relative Hochschild cochains}

To pass to coinvariants we need a cochain that is balanced over
$S$ and respects the two outer actions.  We obtain these properties
by replacing $\widehat\varphi$ by a cohomologous relative cocycle.  Let $C^\bullet_{\mathcal D}(H,S)$ be the unit-normalized
Hochschild complex of the algebra object $H$ in $\mathcal D$.
Its relative subcomplex $C^\bullet_{S,\mathcal D}(H,S)$ consists of
$S$-bimodule maps
\[
                         (H/S)^{\otimes_S n}\longrightarrow S
\]
in $\mathcal D$, with the tensor power of exponent zero understood
to be $S$.

\begin{lemma}\label{lem:relative-Hochschild-comparison}
The natural inclusion
\[
 C^\bullet_{S,\mathcal D}(H,S)
       \longrightarrow C^\bullet_{\mathcal D}(H,S)
\]
induces an isomorphism on cohomology.  The comparison and the cochains
needed to pass to a relative representative may be chosen in each
homogeneous degree.
\end{lemma}

\begin{proof}
The usual section of multiplication on $S$ sends $1$ to
$|G|^{-1}\sum_g g\otimes g^{-1}$.  This separability element has
bidegree $(1,1)$ and the associator is trivial on $S^{\otimes3}$,
so the section is an $S$-bimodule morphism in $\mathcal D$.  Since $\mathcal D$ is semisimple, every
short exact sequence of $S$-bimodules splits after forgetting the actions.
Average a splitting with the separability element in $\mathcal D$,
first for the right action and then for the left action, using the
associativity constraints of $\mathcal D$.  The bimodule identity ensures
that the second averaging preserves right linearity.  Thus
${}_S\mathcal D_S$ is semisimple.

We compare the absolute and relative normalized bar resolutions in
${}_H\mathcal D_H$.  Their terms are, respectively,
\[
 H\otimes(H/\Bbbk1)^{\otimes n}\otimes H,
 \qquad
 H\otimes_S(H/S)^{\otimes_S n}\otimes_S H.
\]
Both are projective.  For the absolute terms, the induction functor
$X\mapsto H\otimes X\otimes H$ is left adjoint to the exact forgetful
functor to $\mathcal D$, where every object is projective.
For the relative terms, the corresponding adjunction identifies their
Hom functors with restriction followed by
$\Hom_{{}_S\mathcal D_S}((H/S)^{\otimes_S n},-)$.
Restriction is exact, and the latter Hom functor is exact by the
semisimplicity just proved.

Before normalization, the natural quotient from the absolute bar
construction to the relative one commutes with multiplication faces,
unit degeneracies, and the augmentation.  The unit extra degeneracy
contracts the underlying augmented complexes.  Passing to the quotients
by the contractible degenerate subcomplexes preserves exactness and
gives the displayed normalized terms.  The quotient is therefore an
augmentation-preserving map between two projective resolutions, and
hence a chain-homotopy equivalence.  Applying
$\Hom_{{}_H\mathcal D_H}(-,S)$ gives the asserted cohomology isomorphism.

All structural maps have degree zero.  The argument also applies in the
externally graded category.  Equivalently, one can take the desired
homogeneous component of a cochain with the prescribed coboundary.
\end{proof}

\begin{cor}\label{cor:mixed-scalar-normalization}
Under \eqref{eq:fixed-projection} and \eqref{eq:fixed-bicoactions}, a
normalized gauge trivial on $S\otimes S$ can be chosen so that
$\widehat\varphi$ is an $S$-relative Hochschild cochain.  In particular,
\begin{equation}\label{eq:mixed-scalar-vanishing}
 \varphi(a,b,c)=0
 \quad\text{if at least one of }a,b,c\text{ belongs to }S.
\end{equation}
The gauge preserves both projection identities and the fixed coactions.
\end{cor}

\begin{proof}
Lemmas~\ref{lem:scalar-Hochschild-cocycle} and
\ref{lem:relative-Hochschild-comparison} give a relative cocycle
$\widehat\varphi_S$ and a normalized $2$-cochain $\widehat f$ such that
\[
 \widehat\varphi-d\widehat f=\widehat\varphi_S.
\]
Take the component of degree $-r$ in this equality.  Since $r>0$, the resulting
$\widehat f$ vanishes on $S\otimes S$.  The gauge
$\varepsilon^{\otimes2}-\tau(\varepsilon_S\circ\widehat f)$ changes
$\widehat\varphi$ to $\widehat\varphi_S$ by
\eqref{eq:scalar-Hochschild-gauge}, while preserving the projection and
coactions.  A normalized relative cochain vanishes whenever an input
lies in $S$.  Equation~\eqref{eq:scalar-logarithmic-conversion} then gives
\eqref{eq:mixed-scalar-vanishing} for the reassociator coefficient $\varphi$.
\end{proof}

\subsection{The actions of the coradical}

Once $\varphi$ vanishes on triples with an entry in $S$,
multiplication by elements of $S$ defines a bimodule structure in
$\mathcal D$.  Identifying it with the original bimodule structure
completes the normalization.

\begin{prop}\label{lem:action-normalization}
By changes of coordinates and gauges satisfying
\eqref{eq:allowed-first-order-changes} with corrections of degree
$-r$, we can arrange that
\begin{enumerate}
\item[\textnormal{(i)}] $\pi$ preserves the coproduct and the product,
and both $S$-coactions are unchanged,
\item[\textnormal{(ii)}] $\widehat\varphi$ is an $S$-relative
Hochschild cocycle,
\item[\textnormal{(iii)}] $m_\tau$ agrees with $m_0$ on
$S\otimes H+H\otimes S$.
\end{enumerate}
Once \textup{(i)} and \textup{(ii)} hold, a change of coordinates
with $\pi\circ s=0$ suffices for \textup{(iii)} and leaves
$\varphi$ unchanged.
\end{prop}

\begin{proof}
Lemmas~\ref{lem:projection-normalization}
and~\ref{lem:coaction-normalization} give \textup{(i)}.
Corollary~\ref{cor:mixed-scalar-normalization} then gives
\textup{(ii)} while preserving \textup{(i)}.

When one input belongs to $S$, \eqref{eq:mixed-scalar-vanishing}
eliminates all terms involving $\varphi$ from quasi-associativity.
The fixed coactions reduce the remaining factors of $\Phi_0$ to
\eqref{eq:bigraded-associativity}, now with $m_\tau$ on these inputs.
Hence $m_\tau|_{S\otimes H}$ and $m_\tau|_{H\otimes S}$ define an
$S$-bimodule in $\mathcal D$ after extension of scalars to $R$.
Since $\pi$ is a bimodule map and is the identity on $S$, the decomposition
\[
 H\otimes R=(S\otimes R)\oplus((\ker\pi)\otimes R)
\]
is a bimodule splitting.

Put $K=\ker\pi$ and regard the deformed bimodule
$K\otimes R$ as an object of \({}_S\mathcal D_S\)
by restriction of scalars to $\Bbbk$.  In the exact sequence
\[
 0\longrightarrow\tau K\longrightarrow
 K\otimes R\longrightarrow K\longrightarrow0,
\]
the subobject $\tau K$ has the base actions since $\tau^2=0$, and the
quotient $K$ has them by reduction modulo $\tau$.
The semisimplicity proved in
Lemma~\ref{lem:relative-Hochschild-comparison} gives a splitting.
Choose a section $j(v)=v+\tau s(v)$.  Its
$R$-linear extension is a bimodule isomorphism from the
constant structure to the deformed one.  Extend it by the identity on
$S$.  The resulting $T_\tau=\id+\tau s$ is a $\mathcal D$-morphism with
$s|_S=0$ and $\pi\circ s=0$.
Since the base actions have degree zero, taking the component of $s$ of
degree $-r$ preserves the bimodule homomorphism identities for $T_\tau$.

The full pullback by $T_\tau$ fixes the two actions.  It preserves the
projection and coactions because $\pi\circ T_\tau=\pi$ and $T_\tau$ preserves
the bigrading.  Finally, $\pi\circ s=0$ gives $K_{\Phi_0}(s)=0$ in
\eqref{eq:actual-coordinate-action}, and the pullback of $\tau\varphi$
differs from $\tau\varphi$ only in order $\tau^2$.  Thus the scalar
coefficient, including its relative properties, is unchanged.
\end{proof}

\section{From a relative cocycle to a gauge}\label{sec:lifting}

We now impose the conditions of
Proposition~\ref{lem:action-normalization}.  They allow us to pass
from $H$ to $B$ by taking right coinvariants.  Multiplication uses
the tensor product over $S$ and comultiplication uses the cotensor
product over $S$.  The interchange of these two products accounts
for the braiding in the Gerstenhaber--Schack differential.

\subsection{Right coinvariants}

Write $\mathcal H_S={}_S\mathcal D_S$ for the category of $S$-bimodule
objects in $\mathcal D$.  The bigrading supplies its objects with left
and right $S$-coactions.  The balanced tensor product $\otimes_S$ is
taken in $\mathcal D$.  For the cotensor product we match the right degree
of the first factor with the left degree of the second and keep
the outer degrees,
\[
 (M\square_S N)_{a,c}=\bigoplus_{b\in G} M_{a,b}\otimes N_{b,c}.
\]
It has diagonal left and right $S$-actions and the usual
reassociation of vector spaces.

For $M\in\mathcal H_S$, its right coinvariants are
$M^{\operatorname{co}S}=\bigoplus_gM_{g,1}$.  For $h\in G$ and
$v\in M^{\operatorname{co}S}$, define $h\rhd v$ by
\begin{equation}\label{eq:coinvariant-action-definition}
                  h\cdot v=(h\rhd v)\cdot h.
\end{equation}
Right multiplication by $h$ identifies $M_{g,1}$ with $M_{gh,h}$.
Indeed, multiplication by $h^{-1}$ gives an inverse up to a nonzero
factor of $\kappa$.  Thus \eqref{eq:coinvariant-action-definition}
determines $h\rhd v$ on each homogeneous component.
For $v_g\in M_{g,1}$ the bimodule identities give
\[
 h\rhd(k\rhd v_g)
 =\frac{\omega(h,k,g)\omega(g,h,k)}{\omega(h,g,k)}
     (hk)\rhd v_g.
\]
This is the factor set of \eqref{eq:projective-character}.
Taking right coinvariants gives an equivalence
$\mathcal H_S\simeq\C$ by \cite[Proposition~3.8]{YD-module}.
Its quasi-inverse $\mathcal F$ sends $X\in\C$ to $X\otimes S$
with grading and actions
\begin{equation}\label{eq:inverse-coinvariant-actions}
\begin{aligned}
 \deg_{G\times G}(v_g\#h)&=(gh,h),\\
 (v_g\#h)\cdot k&=\omega(g,h,k)^{-1}v_g\#hk,\\
 k\cdot(v_g\#h)&=
       \frac{\omega(k,g,h)}{\omega(g,k,h)}(k\rhd v_g)\#kh.
\end{aligned}
\end{equation}
The map $v\#h\mapsto v\cdot h$ identifies
$\mathcal F(M^{\operatorname{co}S})$ with $M$.

Under this equivalence, both products on $\mathcal H_S$ correspond
to the tensor product of $\C$.  The two structure maps of
$\mathcal F$ are
\begin{equation}\label{eq:two-coinvariant-tensorators}
\begin{aligned}
 \mathcal F(X\otimes Y)&\longrightarrow\mathcal F(X)\otimes_S\mathcal F(Y),
 & (v_g\otimes w_h)\#k&\longmapsto
       \omega(g,h,k)^{-1}(v_g\#1)\otimes_S(w_h\#k),\\
 \mathcal F(X\otimes Y)&\longrightarrow\mathcal F(X)\square_S\mathcal F(Y),
 & (v_g\otimes w_h)\#k&\longmapsto
       \omega(g,h,k)^{-1}(v_g\#hk)\otimes(w_h\#k).
\end{aligned}
\end{equation}
These are the inverses of the structure isomorphisms of
\cite[Lemmas~4.4 and~4.8]{YD-module} for $S=\Bbbk G$.
In the first formula, balancing moves the right $S$-factor of the
first input into the second.  In the second, the cotensor condition
forces the middle coaction degrees to be $hk$.  The two monoidal
structures are related by \cite[Lemma~4.11]{YD-module}.

To see how the braiding enters the coproduct on tensor powers,
consider the interchange map on homogeneous tensors
\begin{equation}\label{eq:interchange}
 ((v\otimes w)\otimes_S(u\otimes z))
 \longmapsto (v\otimes_S u)\otimes(w\otimes_S z)
\end{equation}
from the balanced product of two cotensor products to the cotensor
product of two balanced products.  If the bidegrees are
$(a,b),(b,c),(d,e),(e,f)$ in that order, the middle two coaction
degrees in the target are both $be$.  For $s\in G$ the two
balancing factors multiply to
\[
 \frac{\omega(b,s,e)}{\omega(a,s,d)}
 \frac{\omega(c,s,f)}{\omega(b,s,e)}
 =\frac{\omega(c,s,f)}{\omega(a,s,d)},
\]
which is the balancing factor in the source.  The same cancellation
for the two outer actions shows that the map is a bimodule morphism.

On right coinvariants, the tensor
$(v_g\otimes w_h)\otimes(u_i\otimes z_j)$ corresponds by
\eqref{eq:two-coinvariant-tensorators} to
\[
 \bigl((v_g\#h)\otimes(w_h\#1)\bigr)\otimes_S
 \bigl((u_i\#j)\otimes(z_j\#1)\bigr).
\]
After \eqref{eq:interchange}, balance the first pair over $S$.
Since $v_g\#h=(v_g\#1)\cdot h$, we obtain
\[
 (v_g\#h)\otimes_S(u_i\#j)
 =\frac{\omega(h,i,j)}{\omega(g,h,ij)\omega(i,h,j)}
    (v_g\#1)\otimes_S\bigl((h\rhd u_i)\#hj\bigr).
\]
The factor $\omega(g,h,ij)^{-1}$ comes from the associator
\eqref{eq:bigraded-associator} in the balancing relation.
The ratio $\omega(h,i,j)/\omega(i,h,j)$ comes from the left action
in \eqref{eq:inverse-coinvariant-actions}.  Applying the inverse
of the first map in \eqref{eq:two-coinvariant-tensorators} to this
pair introduces the remaining factor $\omega(g,i,hj)$.  On right
coinvariants the interchange is therefore
\begin{equation}\label{eq:interchange-braided}
 (v_g\otimes w_h)\otimes(u_i\otimes z_j)
 \longmapsto
 \frac{\omega(g,i,hj)\omega(h,i,j)}
      {\omega(g,h,ij)\omega(i,h,j)}
 (v_g\otimes(h\rhd u_i))\otimes(w_h\otimes z_j).
\end{equation}
This is the braiding of the middle two factors with the
reassociations of \eqref{eq:YD-associator-convention}.

\subsection{Relative cochains and right coinvariants}

The fixed projection and actions give an identification
$H/S\to\ker\pi$, $\bar a\mapsto a-\pi(a)$.  Thus
$H/S\simeq\mathcal F(B_+)$ in $\mathcal H_S$.  Iterating
\eqref{eq:two-coinvariant-tensorators} gives isomorphisms
\[
 \alpha_p:\mathcal F(B_+^{\otimes p})\longrightarrow(H/S)^{\otimes_Sp},
 \qquad
 \beta_q:\mathcal F(B_+^{\otimes q})\longrightarrow(H/S)^{\square_Sq}.
\]
At exponent zero the object on the $H$ side is $S$, corresponding to
$\mathbf1$ on the $B$ side.  Thus a relative map $u$ with $p$ inputs
and $q$ outputs corresponds to
\begin{equation}\label{eq:Psi-explicit}
 \Psi_{p,q}(u)=\mathcal F^{-1}(\beta_q^{-1}\circ u\circ\alpha_p).
\end{equation}
Here $u$ is a morphism in $\mathcal H_S$ from the indicated balanced
power to the cotensor power.  Both tensor structures preserve the Nichols grading.

For $q=0$ the map $u$ takes values in $S$, whereas a gauge or a
reassociator takes scalar values.  For $p\geq1$ put
$M_p=(H/S)^{\otimes_Sp}$ and let $\rho_p^r$ be its right $S$-coaction.
We pull functionals on $M_p$ back along
$H^{\otimes p}\twoheadrightarrow M_p$ whenever we form a convolution.

\begin{lemma}\label{lem:scalarization}
Composition with the counit $\varepsilon_S$ identifies
the relative maps $U:M_p\to S$ with the functionals $f:M_p\to\Bbbk$
for which
$(f\otimes\id_S)\circ\rho_p^r$ is a morphism in $\mathcal H_S$.  The two
inverse maps are
\[
 \operatorname{sc}_p(U)=\varepsilon_S\circ U,\qquad
 \operatorname{lift}_p(f)=(f\otimes\id_S)\circ\rho_p^r.
\]
For $p=2$ the gauge coefficient corresponding to $U$ is
$f=\operatorname{sc}_2(U)$.  For $U=\widehat\varphi$ the coefficient
of $\tau$ in $\Phi_\tau$ is recovered by
\begin{equation}\label{eq:relative-raw-scalar}
                     \varphi=\Phi_0*\operatorname{sc}_3(U).
\end{equation}
\end{lemma}

\begin{proof}
Right colinearity gives
$U=((\varepsilon_S\circ U)\otimes\id_S)\circ\rho_p^r$, while the counit identity
gives $\varepsilon_S\circ(f\otimes\id_S)\circ\rho_p^r=f$.
Hence the two maps are inverse on the stated spaces.
For \eqref{eq:relative-raw-scalar}, use
\eqref{eq:scalar-logarithmic-conversion}.  Left convolution by $\Phi_0$
multiplies a homogeneous value by $\omega(g_a,g_b,g_c)$.
\end{proof}

\begin{lemma}\label{lem:relative-maps}
Under the conditions of Proposition~\ref{lem:action-normalization},
the corrections induce morphisms in $\mathcal H_S$
\begin{equation}\label{eq:relative-normalized-types}
\begin{aligned}
 \mu&:(H/S)\otimes_S(H/S)\longrightarrow H/S,\\
 \delta&:H/S\longrightarrow(H/S)\square_S(H/S),\\
 \widehat\varphi&:(H/S)^{\otimes_S3}\longrightarrow S.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The two actions are fixed, so $\mu$ vanishes on
$S\otimes H+H\otimes S$.  Also $\pi\circ\mu=0$ by
\eqref{eq:fixed-projection}.  Quasi-associativity with an input in $S$
shows that it is balanced and a bimodule map.  Multiplicativity of the
coproduct and the fixed coactions show that it is a bicomodule map.

For the coproduct correction,
\[
 \delta|_S=0,\qquad
 (\pi\otimes\id)\circ\delta=0=(\id\otimes\pi)\circ\delta.
\]
Its values therefore lie in $(\ker\pi)\otimes(\ker\pi)$.
Applying $\id\otimes\pi\otimes\id$ to the linear term in
coassociativity gives
\[
 \bigl(((\id\otimes\pi)\circ\Delta_0)\otimes\id\bigr)\circ\delta
 =
 \bigl(\id\otimes((\pi\otimes\id)\circ\Delta_0)\bigr)\circ\delta.
\]
This is the defining condition for the cotensor product.
Applying $\pi$ to
the first or third factor instead gives the two outer colinearity identities.
Multiplicativity of $\Delta_\tau$
on $sa$ and $as$, with $s\in G$, gives the two module identities for
$\delta$, since the actions themselves have no correction.
Corollary~\ref{cor:mixed-scalar-normalization} gives the asserted
morphism for $\widehat\varphi$.
\end{proof}

\subsection{The first-order cocycle}

Write $\mu_B,\delta_B,\varphi_B$ for the images of the three
morphisms of Lemma~\ref{lem:relative-maps} under
\eqref{eq:Psi-explicit}, in the order of
\eqref{eq:relative-normalized-types}.  Write
$X^{p,q}(B)=\bigoplus_{\eta\in Q}X^{p,q}(B)_\eta$.
By \eqref{eq:totalization-sign} a cochain $s+f$ with
$s\in X^{1,1}(B)$ and $f\in X^{2,0}(B)$ has coboundary
\begin{equation}\label{eq:boundary-with-fixed-sign}
 D(s+f)=(d_hs+d_vf)-d_vs+d_hf.
\end{equation}
The minus sign in bidegree $(1,2)$ determines how the coproduct
correction enters the following cocycle.

\begin{prop}\label{prop:low-relative-bosonization}
The cochain $z=\mu_B-\delta_B+\varphi_B$ is a $3$-cocycle.
Every coboundary \eqref{eq:boundary-with-fixed-sign} of degree
$-r$ in the Nichols grading is induced by a change of coordinates
and a gauge satisfying \eqref{eq:allowed-first-order-changes}
and preserving the conditions of
Proposition~\ref{lem:action-normalization}.
\end{prop}

\begin{proof}
In bidegrees $(4,0),(3,1),(2,2),(1,3)$ the equation $Dz=0$ reads
\begin{equation}\label{eq:relative-cocycle-components}
 d_h\varphi_B=0,\qquad
 d_h\mu_B=d_v\varphi_B,\qquad
 d_v\mu_B=d_h\delta_B,\qquad
 d_v\delta_B=0.
\end{equation}
The tensor structures in \eqref{eq:two-coinvariant-tensorators}
transport $m_0$ and $\Delta_0$ to $m$ and $\Delta$ on $B$.
Equation~\eqref{eq:interchange-braided} identifies the coproduct
on two inputs with $\Delta_{B\otimes B}$.  Thus the coefficient
of $\tau$ in the identity expressing multiplicativity of $\Delta_\tau$
gives
\[
 \Delta\circ\mu_B-(\mu_B\otimes m+m\otimes\mu_B)\circ\Delta_{B\otimes B}
 = d_h\delta_B.
\]
The left side is $d_v\mu_B$.  On the right, the diagonal actions
give
\[
 (d_h\delta_B)(a,b)
 =\Delta(a)\delta_B(b)-\delta_B(ab)+\delta_B(a)\Delta(b),
\]
with products in the braided tensor product algebra $B\otimes B$.
Coassociativity gives $d_v\delta_B=0$.
The balanced tensor structure transports $d\widehat\varphi=0$ to
$d_h\varphi_B=0$.

It remains to prove $d_h\mu_B=d_v\varphi_B$.  Set
$\xi=\operatorname{sc}_3(\widehat\varphi)$,
$\ell_\tau=m_\tau\circ(m_\tau\otimes\id)$ and
$r_\tau=m_\tau\circ(\id\otimes m_\tau)$.  Write $\dot\ell,\dot r$
for their first-order terms.  By Lemma~\ref{lem:scalarization},
$\Phi_\tau=\Phi_0*(\varepsilon^{\otimes3}+\tau\xi)$.
Multiply $r_\tau*\Phi_\tau=\Phi_\tau*\ell_\tau$ on the left by
$\Phi_0^{-1}$, using convolution for the current coproduct.
The fixed coactions give
$(\Phi_0^{-1}*r_\tau*\Phi_0)(a,b,c)=\kappa(a,b,c)r_\tau(a,b,c)$
on homogeneous inputs.  Since $\kappa r_0=\ell_0$, comparison of
coefficients gives
\begin{equation}\label{eq:scalar-commutator}
 \kappa\dot r-\dot\ell=\xi*\ell_0-\ell_0*\xi.
\end{equation}
On the left the four terms are
\[
 \kappa(a,b,c)\bigl(a\mu(b,c)+\mu(a,bc)\bigr)
       -\mu(ab,c)-\mu(a,b)c,
\]
where juxtaposition denotes $m_0$.  With the balanced tensor
structure this is precisely $d_h\mu_B$ on right coinvariants.

On the right of \eqref{eq:scalar-commutator}, the unit maps $S\square_S H\to H$ and
$H\square_S S\to H$ are induced by $\varepsilon_S\otimes\id$
and $\id\otimes\varepsilon_S$, respectively.  Since
$\xi=\varepsilon_S\circ\widehat\varphi$ on the balanced quotient,
the two terms come from
$\widehat\varphi\square_S\ell_0$ and $\ell_0\square_S\widehat\varphi$
followed by these unit maps.  Here $\widehat\varphi$ is pulled back
to $H^{\otimes_S3}$ by the quotient on each factor.  Iterating
\eqref{eq:interchange} on the three inputs therefore gives
\[
 (\varphi_B\otimes m^{(3)}-m^{(3)}\otimes\varphi_B)
 \circ\Delta_{B^{\otimes3}}=d_v\varphi_B
\]
by \eqref{eq:braided-scalar}.  This proves
\eqref{eq:relative-cocycle-components}.

Finally, consider a coboundary \eqref{eq:boundary-with-fixed-sign}
of degree $-r$.  Since $D$ preserves the Nichols grading, we may
take both $s$ and $f$ of degree $-r$.  Let
$s_H=\Psi_{1,1}^{-1}(s)$ on $\ker\pi$, extended by zero on $S$,
and let $f_H=\operatorname{sc}_2(\Psi_{2,0}^{-1}(f))$ on the
balanced product, pulled back to $H^{\otimes2}$.
Since $\pi\circ s_H=0$, the coordinate change $\id+\tau s_H$ has
$K_{\Phi_0}(s_H)=0$.  By \eqref{eq:actual-coordinate-action} and \eqref{eq:vertical-s},
it adds $d_hs$ to $\mu_B$ and $d_vs$ to $\delta_B$.  The gauge
$\varepsilon^{\otimes2}+\tau f_H$ contributes $d_vf$ to the product
by \eqref{eq:actual-gauge-action} and \eqref{eq:interchange-braided},
and $d_hf$ to $\varphi_B$ by
\eqref{eq:raw-gauge-scalar-conversion}.  Both maps preserve the
projection and coactions.  They preserve the actions because $s_H$
is a bimodule map and $f_H$ vanishes when either input lies in $S$.
Their combined effect on $z$ is \eqref{eq:boundary-with-fixed-sign}.
\end{proof}

\begin{cor}\label{prop:first-order-normalization}
Every deformation \eqref{eq:first-order-actual-structure} with
corrections of degree $-r<0$ can be reduced to $(m_0,\Delta_0,\Phi_0)$
by changes of coordinates and gauges satisfying
\eqref{eq:allowed-first-order-changes} with corrections of that degree.
\end{cor}

\begin{proof}
Apply Proposition~\ref{lem:action-normalization}.  The resulting
cocycle $z$ of Proposition~\ref{prop:low-relative-bosonization}
is a finite sum of components $z_\eta$ with $|\eta|=-r$.  By
Theorem~\ref{thm:vanishing} each $z_\eta$ is a coboundary.
Since $X^{0,2}(B)_\eta=0$ by \eqref{eq:negative}, only bidegrees
$(1,1)$ and $(2,0)$ can occur in a $2$-cochain of degree $\eta$
whose coboundary is $z_\eta$.  Summing these cochains gives
$z=D(s+f)$ with $s$ and $f$ of degree $-r$.
Apply Proposition~\ref{prop:low-relative-bosonization} to $-s,-f$.
This kills $\mu_B,\delta_B,\varphi_B$ and hence $\mu,\delta,\varphi$
by \eqref{eq:Psi-explicit} and \eqref{eq:relative-raw-scalar}.
\end{proof}

\subsection{Induction on the coradical filtration}

We apply Corollary~\ref{prop:first-order-normalization} at each
filtration degree.  Since the filtration is finite, all inverses
needed in the induction are finite sums.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a filtered linear isomorphism $\iota:H\to L$ inducing
$\rho^{-1}$ on the associated graded objects.  We take $\iota|_S=\id$
and choose the representatives of positive degrees in
$\ker\varepsilon_L$ so that $\iota$ preserves the counit.
Write $A=\iota^*L$ for the transported structure on $H$.

Give tensor powers of $H$ the total filtration and give $\Bbbk$
degree zero.  A filtered map lowers degree by at least $r$ if it sends
the $n$-th filtered piece into the $(n-r)$-th, with negative pieces
understood to be zero.  Such lower bounds add under composition and
tensor product.  The differences between the structure maps of $A$
and $(m_0,\Delta_0,\Phi_0)$ lower degree by at least one.

Suppose that the current differences lower degree by at least
$r\geq1$.  In the coquasi--bialgebra identities every term containing
two such differences lowers degree by at least $2r\geq r+1$.
The components of degree $-r$ of the three differences therefore
define a first-order structure of the form
\eqref{eq:first-order-actual-structure}.  The same argument applies
to the changes of coordinates and gauges in
Lemma~\ref{lem:actual-coordinate-gauge-action}, including the
coordinate contribution to the reassociator.

Realize each correction supplied by
Corollary~\ref{prop:first-order-normalization} on the current
filtered structure as $\id+s$ or $\varepsilon^{\otimes2}+f$.
The inverse of $\id+s$ is a finite geometric sum.  For the gauge,
form convolution with the current filtered coproduct.  If $D_0$
is the largest degree of $B$, then $f^{*k}$ vanishes on inputs
of total degree less than $kr$.  In particular,
$f^{*(2D_0+1)}=0$, so the convolution inverse is also a finite
geometric sum.  These transformations preserve the unit, counit
and the structure on $S$.  In degree $-r$ their effect is precisely the first-order
change.  All three differences now lower degree by at least $r+1$.
The largest possible input degrees for the product, coproduct and
reassociator are $2D_0,D_0,3D_0$, respectively.  Thus after at most
$3D_0$ steps the structure is $H$.

For a coordinate change $T$ and gauges $F,J$, we have
\[
 T^*(A^F)=(T^*A)^{F\circ(T\otimes T)},\qquad (A^F)^J=A^{J*F}.
\]
In particular, a gauge $J$ applied after a pullback by $T$ can
be moved before it as $J\circ(T^{-1}\otimes T^{-1})$.  Moving all
gauges to the beginning and composing them by convolution in reverse
order gives $H=C^*(A^{F_H})$, where $C$ is the composite of the
coordinate changes.  Each change fixes $S$ and induces the identity
on the associated graded object, so $\gr C=\id_H$ and the normalized
gauge $F_H$ remains trivial on $S\otimes S$.  Set
\[
 F=F_H\circ(\iota^{-1}\otimes\iota^{-1}),\qquad
 \psi=(\iota\circ C)^{-1}:L^F\longrightarrow H .
\]
Then $F$ is trivial on $L_0\otimes L_0$, and $\psi$ is a filtered
coquasi--bialgebra isomorphism with $\gr_{\corad}\psi=\rho$.
Since a gauge preserves the coalgebra,
$\pi_F=\pi\circ\psi$ is a coalgebra retraction, and
$\Phi_{L^F}=\Phi_H\circ\psi^{\otimes3}=\omega\circ\pi_F^{\otimes3}$
as in \eqref{eq:pullback}.

Transport the quasi-antipode of $L^F$ to $H$ by $\psi$.  By the
finite-dimensional dual of \cite[Exercise~5.13.4]{tensor},
the transported triple $(\mathcal S,\alpha,\beta)$ and the standard
one $(\mathcal S',\alpha',\beta')$ on $H$ are related by a
convolution-invertible functional $u$ with
\[
 \mathcal S'(h)=u(h_1)\mathcal S(h_2)u^{-1}(h_3),\qquad
 \alpha'=u*\alpha,\qquad \beta'=\beta*u^{-1}.
\]
This gives the gauge equivalence.  The induced tensor equivalence
on comodules is the composite of the equivalence defined by $F$
with corestriction along $\psi$.
\end{proof}

{\small\setlength{\bibsep}{2.5pt plus 1pt}
}

\bigskip
\noindent\textbf{Note on publication.}
I will not submit this manuscript to a mathematics journal.
Readers who have worked through and understood the proofs may rewrite
the paper for clarity and submit their version for publication. 

\end{document}